\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz}\usetikzlibrary{calc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}

\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{introthm}{Theorem}

\title{On samarium magnets without magnetization}
\author{Lynx and Opus}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the magnets made of samarium the spins and the orbits of the electrons pull in opposite directions, and there are ferromagnets where the total magnetization vanishes at a certain temperature, with the spins still being ordered. We study these magnets, starting with the real compounds, and removing then the ingredients one by one. With the parameters known for SmAl$_2$ we compute the temperatures where the magnetization vanishes, when adding gadolinium, and we compare with the experiments. We do the same for SmCd with neodymium, where a small change of one parameter explains both the concentration where the effect starts, and the size of the temperatures. We show that each compound has a window for the strength of its metallic part, where the magnetization vanishes with no doping, and that SmAl$_2$, SmZn and SmCd are close to their windows. We prove that the spin and the orbit are locked when the spin-orbit coupling is very strong, for any crystal field and at any temperature, and we compute the windows at the next order. Without crystal field the window has explicit bounds. Without metal we prove, in the mean field theory and with all the levels of the ion, that the magnetization vanishes at some temperature as soon as $T_c>T_*$, with $T_*=318$ K. For $T_c\leq1390$ K this condition is also necessary, and the temperature is unique, with the help of a computer. This leads to a recipe for a magnet without magnetization near the room temperature, having samarium as only magnetic atom. Finally, we go beyond the mean field theory. We prove that the clusters of samarium with a few gadolinium ions have ground states with no magnetization, for certain values of the exchange, and we show that the spin waves lock the spin and the orbit at low temperature, up to a correction of order $T^{5/2}$, which helps the spin.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}\renewcommand{\numberline}[1]{\makebox[1.7em][l]{#1}}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Can a magnet have no magnetization? For an antiferromagnet the answer is yes, and for a trivial reason, half of the atoms being magnets in one direction, and the other half in the opposite direction. Samarium does something more subtle. In 1999 Adachi and Ino~\cite{AI} took the ferromagnet SmAl$_2$, where all the spins of the samarium atoms are parallel, and they replaced about 2 percent of the samarium by gadolinium. At a certain temperature, between 60 and 80 K, the magnetization vanishes, and all the spins are still parallel.

The explanation is in the atom. In crystals samarium is usually the ion Sm$^{3+}$, with 5 electrons in the shell $4f$, having total spin $S=5/2$ and orbital momentum $L=5$. These 2 vectors are opposite, and the magnetic moment is $L+2S$, in Bohr magnetons. So the orbit gives $5$ at most, the spin gives $5$ at most, and the total is a small difference. Among all the lanthanides having opposite spin and orbit, samarium is the only one with $L=2S$. In a ferromagnet the spins are ordered by the exchange forces, the orbits follow, and there is a battle between 2 ordered quantities. The winner can depend on the temperature, and when it does, there is a temperature where nobody wins.

The theory for one ion goes back to White and Van Vleck~\cite{WV}, and the theory for the metals SmZn, SmCd and SmAl$_2$ was done by Adachi, Ino and Miwa~\cite{AIM}. Four ingredients enter, namely the spin-orbit coupling $\lambda L\cdot S$, with $\lambda=430$ K, the exchange between the spins, the crystal field, and the electrons of the metal. These electrons are polarized by the spins, and they have a moment $2rS$, parallel to the one of the spins, with $r$ being a number which depends on the metal. We start with the real compounds, with everything inside, and then we remove the ingredients one by one. The compounds become more and more ideal, and the theorems become better and better.

\medskip
\emph{The real compounds.} We use the parameters of~\cite{AIM}, obtained from the magnetization of the pure compounds. For SmAl$_2$ with gadolinium, a single number is fitted, which is the force between Gd and Sm, compared with the one between Sm and Sm. We find $0.57$, from the temperature $81$ K measured with $1.8$ percent of Gd. Then the same number gives the other temperatures with an error of a few K, and it is also the number for which the Curie temperature does not change with Gd, as observed. For SmZn and SmCd, where the spin wins, one should use neodymium instead, as suggested in~\cite{AI}. For SmCd this was done by Li, Su and Zhu~\cite{LSZ}, who found that the magnetization vanishes somewhere with $6$ percent of Nd or more, and up to $105$ K. With the parameters of~\cite{AIM} our model finds zeros already with $4$ percent of Nd, where the experiment has none. But if we change only one number, which is $r$, in order to have $105$ K for $10$ percent of Nd, then the zeros start at $4.2$--$5.2$ percent, which is exactly between the last sample without a zero, and the first sample with one. For SmZn with Nd we know of no experiment, and the model gives zeros starting from $2.3$--$2.9$ percent.

With no doping, the magnetization of a compound vanishes at some temperature when the number $r$ is in a certain window. In the model of~\cite{AIM}, which uses 2 levels of the ion, SmAl$_2$ is below its window, by 11--14 percent, and SmZn and SmCd are above theirs, by 12--17 percent. So nature misses these magnets by little, and on both sides. If we use the same parameters, but with all the 6 levels of the ion, then SmAl$_2$ enters inside its window. This shows how close it is, but also that the details of the model are important.

\medskip
\emph{The locking.} Why are these magnets so rare? Our first theorem says that, when the spin-orbit coupling is the biggest energy, there is no battle at all.

\begin{introthm}\label{A}
Consider any finite lattice of ions {\rm Sm}$^{3+}$, with any exchange forces, any crystal fields and any $r$. When $\lambda\to\infty$, with the other parameters and the temperature being fixed, the magnetization becomes $\frac27(1-5r)J$, with $J$ being the total angular momentum. So for $r=\frac15$ it vanishes at all the temperatures, and for $r\neq\frac15$ it vanishes only when $J$ does.
\end{introthm}

For $r=\frac15$ we have an invisible magnet. Its magnetization is $0$, it does not feel the magnetic fields, and it is still an ordinary ferromagnet, for instance with the usual spin waves. For real samarium $\lambda$ is not infinite, and the magnets that we look for live in the next order. We compute this order for the cubic crystals, in the mean field theory. Near the Curie temperature the formula is completely explicit, for any crystal field, and it contains the one of White and Van Vleck. It explains why SmZn has a narrow window and SmAl$_2$ a wide one.

\medskip
\emph{No crystal field.} Here the whole window can be computed by hand. The result is as follows.

\begin{introthm}\label{B}
In the mean field theory, without crystal field, and to first order in $t=T_c/T_0$, with $T_c$ being the Curie temperature and $T_0=\frac{35}{48}\lambda$, the magnetization vanishes at some temperature below $T_c$ precisely when
\[
 \frac15-\frac{7t}{25}<r<\frac15-\frac{9t}{50}
\]
and this temperature is unique.
\end{introthm}

The proof shows where the effect comes from. The ground state of the ion is mixed by the exchange with the next level less than the average state is, with the ratio being $\frac9{14}$. If this ratio was $1$, there would be no such magnets.

\medskip
\emph{No metal.} Here we do not need approximations in $1/\lambda$, and we can use the complete ion, which has $66$ states.

\begin{introthm}\label{C}
In the mean field theory, without crystal field and with $r=0$, there is exactly one ordered state, up to rotations, at each temperature $0<T<T_c$, and it depends continuously on the temperature. At low temperature the orbit wins. Near $T_c$ the spin wins if $T_c>T_*$, and the orbit wins if $T_c<T_*$, where $T_*=0.738507\ldots\lambda$. So if $T_c>T_*$, which is $318$ K, the magnetization vanishes at some temperature $0<T<T_c$, with the spins being ordered. For $T_c\leq1390$ K this temperature is unique, and there is no such temperature when $T_c\leq T_*$.
\end{introthm}

The uniqueness is proved with the help of a computer, by using ball arithmetic, which controls all the errors.

This is our recipe for a magnet without magnetization having samarium as only magnetic atom. We need few conduction electrons, and a big Curie temperature. Surprisingly, the temperature of the zero depends very little on the Curie temperature, and in the ideal case it is between about $314$ and $318$ K for all the Curie temperatures up to $680$ K, which is just above the room temperature. The crystal field does not destroy the zero, for all the cubic fields that we tried, of the size of those in the real compounds, or bigger. It moves the zero, and in most of the cases it lowers the Curie temperature which is needed, to 200--300 K. We do not know if such a compound exists. SmN has almost no metallic part, but it orders at 27 K, and SmScGe orders at 270 K, but it is a metal.

\medskip
\emph{No mean field.} At zero temperature we can study the full quantum model. We can also add gadolinium, whose ion Gd$^{3+}$ has $L=0$ and $S=7/2$, at any places in the lattice.

\begin{introthm}\label{D}
Consider a lattice with $n$ ions {\rm Sm}$^{3+}$ and $m$ ions {\rm Gd}$^{3+}$, at any places, with ferromagnetic exchange forces between the spins, connecting all the ions, no crystal field and $r=0$. Then the ground state has total angular momentum $J=\frac12|5n-7m|$. For $7m<5n$ its magnetization along the angular momentum, with the orbit counted positively, satisfies
\[
 M\geq-7m+\frac{5n+7m}{5n-7m+2}
\]
and so for pure samarium the orbit always wins. When $1\leq m<\frac{5n+2}{49}$, we can multiply all the exchange forces by a certain positive number, such that the magnetization of the ground state becomes exactly $0$, although $J\neq0$.
\end{introthm}

The simplest example is with $10$ ions of samarium and $1$ ion of gadolinium, where $J=\frac{43}2$. So the magnets without magnetization are not an artifact of the mean field theory. At low temperature the first excitations are the spin waves. A long spin wave turns the spins and the orbits together, and so it cannot change the winner. We show, in the linear spin wave theory, that the ratio between the orbit and the spin is constant up to the order $T^{3/2}$, where both of them decrease, and that the first correction is of order $T^{5/2}$, and always helps the spin, as in the mean field theory.

\medskip
\emph{What is proved.} Theorems~\ref{A} and~\ref{D} are about the full quantum models. Theorems~\ref{B} and~\ref{C}, and everything which is at nonzero temperature and at finite $\lambda$, except for the spin waves, are in the mean field theory, which can be wrong by 10 percent or more for the temperatures. The numbers come from computer programs in Python, which are available with the paper, and which are mentioned where they are used.

This paper continues our work on magnetism in the left part of the lanthanides, after praseodymium~\cite{LC} and neodymium~\cite{OL}. The paper is organized as follows. In sections 1--3 we discuss the ion, then the compounds with doping, and the compounds without doping. In sections 4--5 we prove the locking theorem, and we study the crystal field. In sections 6--7 we remove the crystal field, and then the metal. In sections 8--9 we remove the mean field theory, first at zero temperature, and then at low temperature, and section 10 is about the room temperature, and contains some questions.

\medskip
{\em Acknowledgements.} We would like to thank GPT for 2 very useful reports on this paper, and in particular for the proof of the existence of the zero in Theorem~\ref{C}, for the exact zeros on any lattice in Theorem~\ref{D}, for the exact computation of the sign for the spin waves, and for the example with 2 zeros in a crystal field.

\section{Samarium ions inside a crystal}

We first recall some well-known things about the ion Sm$^{3+}$, for which we refer to~\cite{AB,VV}. We have $S=\frac52$ and $L=5$, and the spin-orbit coupling is $\lambda L\cdot S$ with $\lambda>0$. The total angular momentum $J=L+S$ takes the values $\frac52,\frac72,\ldots,\frac{15}2$, and we have
\[
 L\cdot S=\frac12\left(J(J+1)-L(L+1)-S(S+1)\right) .
\]
So the level $J=\frac52$ is the lowest one, and the next level $J=\frac72$ is at distance $D=\frac72\lambda$. We take $\lambda=430$ K, as in~\cite{AIM}, and we measure the energies in K.
\begin{center}
\begin{tikzpicture}[y=.00031cm,font=\small]
\foreach\J/\E in{5/0,7/1505,9/3440,11/5805,13/8600,15/11825}{\draw[magenta,thick](0,\E)--(3,\E);\node[left]at(-.1,\E){$J=\J/2$};\node[right]at(3.1,\E){\E\ K};}
\begin{scope}[xshift=8cm]
\draw[->,thick,magenta](0,0)--(0,10000)node[above]{orbit, $30/7$};\draw[->,thick,blue](1,10000)--(1,1667)node[below]{spin, $25/7$};\draw[->,thick,brown](2.6,0)--(2.6,1667)node[above]{total, $5/7$};
\end{scope}
\end{tikzpicture}
\end{center}

The magnetic moment along an axis is $-(L_z+2S_z)$, in Bohr magnetons. The sign will play no role, and we use the moment $M=L_z+2S_z=J_z+S_z$. In the state with $J=J_z=\frac52$ the orbit contributes $\frac{30}7$, the spin contributes $-\frac{25}7$, and the total is $\frac57$, as in the above picture. We say that the orbit wins. When the magnetization has the direction of the spins, we say that the spin wins.

The exchange forces act on the spins only. In the mean field theory, each ion feels a field $h$ acting on its spin, and the Hamiltonian of the ion is
\[
 H=\lambda L\cdot S+V-hS_z ,\qquad h=j\langle S_z\rangle ,
\]
where $V$ is the crystal field, acting on $L$, and $j>0$ is the strength of the exchange. In the notations of~\cite{AIM} we have $j=2\mathcal J_{ff}$. The Curie temperature $T_c$ is the one where a solution with $\langle S_z\rangle\neq0$ appears. If $\chi(T)$ is the derivative of $\langle S_z\rangle$ with respect to $h$ at $h=0$, it is given by $j\chi(T_c)=1$.

In a cubic crystal we have 2 parameters $A_4,A_6$, in K, which are the numbers $A_4\langle r^4\rangle$ and $A_6\langle r^6\rangle$ of~\cite{AIM}. For one electron at the point $(x,y,z)$ of the unit sphere, $V$ is
\[
 20A_4\left(x^4+y^4+z^4-\frac35\right)+A_6P_6(x,y,z) ,
\]
with $P_6$ being the cubic harmonic of degree 6 which equals 16 at $(0,0,1)$. We compute the action on the 5 electrons by regarding them as 2 holes in a half-filled shell, with \texttt{ion.py} and \texttt{crystal.py}. The level $J=\frac52$ splits into a doublet $\Gamma_7$ and a quartet $\Gamma_8$, see~\cite{LLW}.

Finally, in a metal the electrons are polarized by the spins of the ions, with a moment $2rS$ for each ion, where $r$ is the number denoted $J\rho$ in~\cite{AIM}. For the 3 compounds studied there $r$ is positive, and so the metal helps the spin. The total moment for each ion is then
\[
 M=L_z+(2+2r)S_z=J_z+(1+2r)S_z .
\]

These are all our ingredients. The parameters obtained in~\cite{AIM} are as follows, with 3 sets for each compound, and with $j,A_4,A_6$ in K. The last line contains the Curie temperatures, computed with the program \texttt{crystal.py}.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|c|c|c|c|c|}\hline
&\multicolumn{3}{c|}{SmZn}&\multicolumn{3}{c|}{SmCd}&\multicolumn{3}{c|}{SmAl$_2$}\\\hline
$j$&75.2&75.2&73.6&105.4&105.4&105.4&72.4&72.8&73.8\\\hline
$r$&0.112&0.113&0.106&0.105&0.100&0.100&0.062&0.059&0.051\\\hline
$A_4$&189&160&220&215&180&250&50&100&200\\\hline
$A_6$&0&$-25$&12&0&$-49$&14&111&119&139\\\hline
$T_c$&127&128&123&195&194&194&124&124&124\\\hline
\end{tabular}
\end{center}

For these compounds we use, as in~\cite{AIM}, the 2 lowest levels of the ion, which are $J=\frac52$ and $J=\frac72$, and the spins along the axis $111$. The same program recovers the values of the moments in~\cite{AIM}, with an error of at most $0.02$. Here are the moments at zero temperature, for the first set of each compound.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|l|}\hline
&orbit&spin&metal&total&winner\\\hline
SmZn&4.01&3.65&0.41&0.05&spin\\\hline
SmCd&4.19&3.85&0.40&0.06&spin\\\hline
SmAl$_2$&4.37&3.87&0.24&0.26&orbit\\\hline
\end{tabular}
\end{center}

So inside the ion the orbit wins in all the 3 cases, and it is the metal which changes the winner in SmZn and SmCd. We will need one more thing, which explains why samarium is special among the lanthanides.

\begin{prop}\label{sat}
At zero temperature, with no crystal field and no metal, the moment of an ion with $L$ and $S$ opposite goes to $L-2S$ when the exchange field $h$ goes to infinity. For the ions {\rm Ce}$^{3+}$, {\rm Pr}$^{3+}$, {\rm Nd}$^{3+}$, {\rm Pm}$^{3+}$, {\rm Sm}$^{3+}$ this number is $2,3,3,2,0$.
\end{prop}

\begin{proof}
For $h\to\infty$ the spin is saturated, $S_z=S$, and then the energy $\lambda L_zS$ is minimal for $L_z=-L$. So the moment is $L-2S$, in the direction of the orbit. The values of $(L,S)$ for the 5 ions are $(3,\frac12)$, $(5,1)$, $(6,\frac32)$, $(6,2)$, $(5,\frac52)$.
\end{proof}

So a very strong exchange brings the moment of Sm$^{3+}$ to $0$, but this is not what happens in the real magnets, where $h$ is smaller than $\lambda$. There the moment vanishes because of a competition between smaller effects, which are the subject of this paper.

\section{Doping by gadolinium and neodymium}

We start with the most complicated magnets, where a part of the samarium is replaced by another lanthanide. In SmAl$_2$ the orbit wins, and we can help the spin by adding gadolinium. The ion Gd$^{3+}$ has $L=0$ and $S=\frac72$, so it is a big spin, with no orbit. The spins of Sm and Gd are parallel, as it is always the case in these compounds, and each Gd contributes $7$ Bohr magnetons to the spins.

Consider Sm$_{1-x}$Gd$_x$Al$_2$. In the mean field theory the spins $s$ and $s'$ of Sm and Gd feel the fields
\[
 h=j\left((1-x)s+kxs'\right) ,\qquad h'=j\left(k(1-x)s+k^2xs'\right) ,
\]
where $k$ is the force between Gd and Sm, compared with the one between Sm and Sm. The square in the second formula is an assumption, coming from the idea that all the forces are mediated by the same electrons, which see only the spins. The metal has the moment $2r((1-x)s+kxs')$. For $j,r,A_4,A_6$ we take the parameters of~\cite{AIM} for SmAl$_2$, without any change, and so there is only one free number, which is $k$.

The program \texttt{doping.py} computes the temperatures where the magnetization vanishes, at $k=1$, and \texttt{coupling.py} finds the value of $k$ which gives the measured temperature for 1.8 percent of Gd. The intervals in the table come from the 3 sets of parameters.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|}\hline
percent of Gd&1.8&2.4&2.6&3\\\hline
measured&81 K \cite{AI}&66--67 K \cite{CSB}&64 K \cite{AI}&50 K \cite{Wu}\\\hline
computed with $k=1$&72--73 K&56--58 K&51--53 K&39--41 K\\\hline
computed with $k=0.57$&81 K&64--65 K&58--59 K&46--48 K\\\hline
\end{tabular}
\end{center}

With nothing fitted, the temperatures are about 10 K too low. With $k=0.57$ they are right, up to a few K, and a bit too low. The 3 sets of parameters give in fact $k=0.573,0.572,0.560$, and in the table we use $k=0.57$ for all of them.

There is an independent test for this value. By linearizing the above equations, the Curie temperature with Gd is given by
\[
 1=j\left((1-x)\chi(T_c)+\frac{21k^2x}{4T_c}\right) ,
\]
where $\chi$ is the susceptibility of Sm. So the Curie temperature does not depend on $x$ precisely when $k^2=\frac{4T_c}{21j}$, with $T_c$ being the one of SmAl$_2$. The 3 sets of parameters give $k=0.572,0.570,0.566$ for this value. Now according to~\cite{AI}, the Curie temperature increases by at most 1 or 2 K when adding 2 or 3 percent of Gd. With 2.6 percent, an increase by 1 K would correspond to $k=0.64$, and by 2 K to $k=0.70$, while for $k=1$ it would be of 7--9 K, as computed with \texttt{neutrons.py}. So 2 different experiments lead to similar numbers. The magnetization is as follows, with the 2 measured temperatures as dots.
\begin{center}
\begin{tikzpicture}[x=.075cm,y=12cm,font=\small]
\draw[->](0,-.1)--(0,.3)node[above]{$M$};\draw[->](0,0)--(135,0)node[right]{$T$ (K)};
\foreach\y in{-.1,.1,.2}\draw(1,\y)--(-1,\y)node[left]{$\y$};
\foreach\x in{40,80,120}{\draw(\x,.005)--(\x,-.005);\node[below]at(\x,-.075){$\x$};}
\draw[magenta,thick]plot[smooth]coordinates{(0,0.2586) (8,0.2586) (16,0.2584) (24,0.2554) (32,0.2456) (40,0.2282) (48,0.2053) (56,0.1794) (64,0.1529) (72,0.1272) (80,0.103) (88,0.08057) (96,0.06003) (104,0.04145) (112,0.02493) (118,0.01389) (121,0.008645) (123,0.00491) (124.4,0.0)};\draw[blue,thick]plot[smooth]coordinates{(0,0.1236) (8,0.1236) (16,0.1236) (24,0.1219) (32,0.1143) (40,0.1001) (48,0.08101) (56,0.05978) (64,0.03868) (72,0.01917) (80,0.002106) (88,-0.01202) (96,-0.02278) (104,-0.02952) (112,-0.03095) (118,-0.02651) (121,-0.02088) (123,-0.01405) (124.4,0.0)};\draw[brown,thick]plot[smooth]coordinates{(0,0.06359) (8,0.06359) (16,0.06376) (24,0.06251) (32,0.05596) (40,0.04311) (48,0.02578) (56,0.006615) (64,-0.0121) (72,-0.02885) (80,-0.04275) (88,-0.05319) (96,-0.05961) (104,-0.06109) (112,-0.05581) (118,-0.04448) (121,-0.034) (123,-0.02246) (124.4,0.0)};
\fill[blue](81,0)circle(2pt);\fill[brown](64,0)circle(2pt);
\node[magenta]at(75,.17){no Gd};\node[blue]at(21,.145){$1.8$ percent};\node[brown]at(21,.035){$2.6$ percent};
\node[left]at(-14,.15){orbit wins};\node[left]at(-14,-.05){spin wins};
\end{tikzpicture}
\end{center}

At zero temperature the magnetization vanishes with about $3.45$ percent of Gd, and for slightly more Gd the spin wins at all the temperatures. Let us look now at the details of the battle. Here the experiments do not agree. With X-rays, Taylor et al.~\cite{TDB} found that the spin of the ion wins above the compensation temperature. With neutrons, in a field of 8 T, Chatterji, Stunault and Brown~\cite{CSB} found that the orbit is slightly bigger on both sides, and that the difference, which is $0.15(2)$ Bohr magnetons, is due to the metal.

In our model, for $1.8$ percent of Gd, the orbit of the ion Sm$^{3+}$ is bigger than its spin at all the temperatures where we computed it, with \texttt{coupling.py}. For instance with the second set of parameters, at 81 K, we have $3.24$ for the orbit, $2.96$ for the spin, $0.10$ for Gd and $0.18$ for the metal. At a compensation temperature the difference between the orbit and the spin is the sum of the parts of Gd and of the metal. With $2.4$ percent of Gd this is $0.17$--$0.21$ for the metal, and $0.32$--$0.36$ for both, for each Sm. In the experiment the part of Gd is not discussed separately, and so it is not clear which of these 2 numbers should be compared with $0.15(2)$. The first one is close to it, and the second one is twice too big. In both cases the model is on the side of the neutrons, concerning the winner inside the ion.

Another remarkable fact is that, near the compensation temperature, these magnets are very hard to turn. Bersweiler et al.~\cite{BD} studied films with $2.8$ percent of Gd, in fields up to 17 T, and they estimated that more than 20 T are needed. This is easy to understand. A magnetic field $B$ has almost no magnetization to act on, while the crystal field still wants the spins along the axis $111$. To see this, we computed the free energies $F_{111},F_{110},F_{001}$ in the mean field theory, with the magnetization along the 3 axes, with \texttt{anisotropy.py}. The axis $111$ is always the best one, as in the experiments on SmAl$_2$, and the next one is usually $110$. We take the smallest of the differences $F_{110}-F_{111}$ and $F_{001}-F_{111}$, and by dividing it by $M$ we obtain a magnetic field. This is not the field where the magnet really turns, which depends on the domains and on the path, but it gives the scale of the phenomenon. Here it is, with the second set of parameters and $k=0.57$.
\begin{center}
\begin{tikzpicture}[x=.085cm,y=.0028cm,font=\small]
\draw[->](0,0)--(0,1350)node[above]{$B$ (T)};\draw[->](0,0)--(125,0)node[right]{$T$ (K)};
\foreach\y in{400,800,1200}\draw(1,\y)--(-1,\y)node[left]{$\y$};
\foreach\x in{20,40,60,80,100}\draw(\x,15)--(\x,-15)node[below]{$\x$};
\draw[dashed,brown](53.5,0)--(53.5,1300);
\begin{scope}\clip(0,0)rectangle(125,1300);\draw[magenta,thick]plot coordinates{(0,334.4) (5,334.4) (10,334.0) (15,328.9) (20,316.2) (25,301.3) (30,291.5) (35,294.2) (40,321.3) (45,411.1) (48,566.9) (50,845.9) (51,1184.0) (52,2113.0)};\draw[magenta,thick]plot coordinates{(55,1152.0) (56,714.4) (57,505.4) (58,383.5) (60,248.1) (65,114.4) (70,63.91) (75,38.91) (80,24.76) (90,10.5) (100,4.281) (110,1.405)};\end{scope}
\node at(92,800){$2.8$ percent of Gd};
\end{tikzpicture}
\end{center}

The curve explodes at the compensation temperature. The real magnets turn at much smaller fields, but the qualitative picture is the same, with the huge values being below and near the compensation temperature, and with a fast decrease above it.

Let us discuss now SmZn and SmCd. Here the spin wins, and we must help the orbit. Adachi and Ino suggested in~\cite{AI} to use neodymium. The ion Nd$^{3+}$ has $S=\frac32$, $L=6$ and $J=\frac92$, with $g=\frac8{11}$, and its moment is $\frac{36}{11}$, in the direction of the orbit. But we should be careful, because the crystal field acts on Nd too. We assume that it has the same parameters $A_4,A_6$ as for Sm, and we use the operators of Stevens~\cite{St} for the level $J=\frac92$. The program \texttt{neodymium\_field.py} finds that, along the axis $111$, the moment of Nd is reduced from $3.27$ to $1.9$--$2.5$, and it gives the following results, where the intervals come from the 3 sets of parameters, and from taking $k=1$ or $k=0.57$.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|}\hline
&zero starts at&with 3 percent of Nd&with 4 percent of Nd\\\hline
SmZn&2.3--2.9 percent&20--66 K&48--86 K\\\hline
SmCd&2.7--3.8 percent&up to 60 K, or none&34--94 K\\\hline
\end{tabular}
\end{center}

For SmCd this can be compared with the experiment of Li, Su and Zhu~\cite{LSZ}. They found no zero with 4 percent of Nd, above 8 K, and they found zeros with 6, 8 and 10 percent, going up to 105 K. So the above numbers are wrong at 4 percent, and the real magnet needs more Nd than the computed one.

What is wrong in the computation? The moment of pure SmCd is $0.06$, which is a small difference of big numbers, and a small error in the parameters can change it a lot. So let us keep everything as before, with $k=0.57$ as for SmAl$_2$, and change only $r$, in order to have $105$ K for 10 percent of Nd. The results are as follows, for the 3 sets of parameters, called C1, C2, C3, computed with the program \texttt{cadmium\_moment.py}. We have here the number $r$, the moment of pure SmCd at zero temperature, the percentage of Nd where the zeros start, and then the temperature of the zero, for several percentages.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|c|c|c|c|}\hline
&$r$&moment&zero from&2&4&6&8&10 percent\\\hline
C1&0.119&0.12&5.2&none&none&55 K&87 K&105 K\\\hline
C2&0.102&0.07&4.2&none&none&67 K&90 K&105 K\\\hline
C3&0.113&0.11&5.0&none&none&54 K&87 K&105 K\\\hline
measured&&&4--6&none&none&yes&yes&105 K\\\hline
\end{tabular}
\end{center}

So with $r$ bigger by 2--13 percent the model agrees with all the facts which are in the abstract of~\cite{LSZ}, and it makes 2 predictions. The temperatures with 6 and 8 percent of Nd should be 54--67 K and 87--90 K, and the moment of pure SmCd, in the samples of~\cite{LSZ}, should be bigger than the one of~\cite{AIM}. Both of them can be compared with the measured curves.

For SmZn we know of no experiment, and the above numbers should be taken with care, for the same reason. Another magnet where the spin wins is SmScGe, and here the magnetization vanishes at about 90 K, with 9 percent of Nd, as found by Kulkarni et al.~\cite{KDM}. What is common to all these magnets is the following simple fact.

\begin{thm}\label{dop}
Consider a magnet in the mean field theory, possibly with several types of ions, where the spins are ordered at all the temperatures below $T_c$, with the order depending continuously on the temperature. If one of the spin and orbit wins at zero temperature, and the other one wins near $T_c$, then the magnetization vanishes at some temperature $0<T<T_c$, where the spins are ordered.
\end{thm}

\begin{proof}
The magnetization is a continuous function of the temperature, and it has different signs near the $2$ ends. So it vanishes somewhere in between.
\end{proof}

So when adding Gd or Nd, the good percentages are those for which exactly one of the 2 signs has changed, compared with the pure compound. What happens when both signs are the same? In this case we must look inside the interval, because there can be $2$ zeros. This really happens in our model, for SmAl$_2$ with the second set of parameters, $k=0.57$, and $3.45$ percent of Gd. The program \texttt{levels.py} finds that the spin wins at both ends, but that the orbit wins between $13.4$ and $21.7$ K, by a very small amount, of order $10^{-4}$. The interval of concentrations where this happens is too narrow for an experiment, but it shows that one should be careful.

Theorem~\ref{dop} is trivial, but it is the principle behind most of what follows. We only need to know 2 signs, one at zero temperature and the other one near the Curie temperature, and not the magnetization itself. And signs can be obtained from theorems.

\section{Windows for the undoped magnets}

Let us remove now the doping. For a pure compound we have the exchange $j$, the crystal field $A_4,A_6$, and the metal $r$. The state of the ions depends only on the first 3 parameters, because in our model the effect of the metal on the spins is already included in $j$. So we can fix $j,A_4,A_6$ and see what happens when $r$ varies.

\begin{defn}
For $T<T_c$ we denote by $R(T)$ the number
\[
 R(T)=-\frac{\langle L_z+2S_z\rangle}{2\langle S_z\rangle}
\]
computed in the state of the magnet, which is the difference between orbit and spin, divided by the spin. We denote by $r_0$ its value at zero temperature, and by $r_1$ its limit at $T_c$.
\end{defn}

The total moment being $\langle L_z+2S_z\rangle+2r\langle S_z\rangle$, it vanishes at the temperature $T$ precisely when $r=R(T)$. So the function $R$ contains all the information. If it is monotone, there is a zero precisely when $r$ is between $r_0$ and $r_1$, and the zero is unique. We call this interval the window of the compound.

We computed $R(T)$ with the program \texttt{window.py}, for the 9 sets of parameters in~\cite{AIM}. In all the cases $R$ is decreasing, and so the window is $r_1<r<r_0$. Here are the results.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|l|}\hline
&$r_1$&$r_0$&actual $r$&\\\hline
SmAl$_2$&0.057--0.071&0.119--0.129&0.051--0.062&below, by 11--14 percent\\\hline
SmZn&0.072--0.077&0.092--0.099&0.106--0.113&above, by 12--13 percent\\\hline
SmCd&0.040--0.044&0.083--0.089&0.100--0.105&above, by 16--17 percent\\\hline
\end{tabular}
\end{center}

Here is the same table as a picture, for the first set of parameters of each compound, with the windows in magenta, and with the actual values of $r$ as dots.
\begin{center}
\begin{tikzpicture}[x=70cm,y=.8cm,font=\small]
\draw[->](.02,0)--(.15,0)node[right]{$r$};
\foreach\x in{.04,.08,.12}\draw(\x,.08)--(\x,-.08)node[below]{$\x$};
\draw[magenta,line width=6pt](.0707,3)--(.1288,3);\draw[magenta,line width=6pt](.0763,2)--(.0984,2);\draw[magenta,line width=6pt](.044,1)--(.0886,1);
\fill[blue](.062,3)circle(3pt);\fill[blue](.112,2)circle(3pt);\fill[blue](.105,1)circle(3pt);
\node[left]at(.03,3){SmAl$_2$};\node[left]at(.03,2){SmZn};\node[left]at(.03,1){SmCd};
\end{tikzpicture}
\end{center}

Here the percentages are the distances to the closest end of the window, divided by the actual $r$, for each set of parameters separately. So these 3 magnets do not have a compensation temperature, but they miss it by little. In SmAl$_2$ the metal is slightly too weak, and in SmZn and SmCd it is slightly too strong. This suggests to look for magnets without magnetization by changing the nonmagnetic atoms, instead of doping with magnetic lanthanides, an idea which appears already in~\cite{PA}. For instance a part of the Zn or of the Cd could be replaced by something which gives fewer electrons to the metal, or a part of the Al by something which gives more.

We should mention that all this is about the model of~\cite{AIM}, with the 2 lowest levels of the ion. If we use the same parameters, and all the 6 levels, then SmZn and SmCd remain above their windows, but SmAl$_2$ enters inside, with $r_1=0.036$--$0.051$ and $r_0=0.088$--$0.097$, and with a zero at 102--105 K, as computed with \texttt{levels.py}. The real SmAl$_2$ has no such zero, and this only means that the parameters, which were fitted with 2 levels, should be fitted again with 6 levels. 
There is another way to enter in the window, which is by increasing the exchange. Let us multiply $j$ by a number, in SmAl$_2$, without changing $r,A_4,A_6$. We obtain the following, the intervals coming as usual from the 3 sets of parameters.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|}\hline
exchange multiplied by&1&1.15&1.3&1.5\\\hline
$T_c$&124 K&147--149 K&171--174 K&204--209 K\\\hline
zero at&none&138--141 K&141 K&142--146 K\\\hline
\end{tabular}
\end{center}

So with an exchange stronger by 15 percent, we should have a zero at about 140 K, without any doping. This could perhaps be done with pressure, but we do not know what pressure does to $j$ and $r$.

Let us explain these results, at least near the Curie temperature. In this case the field $h$ acting on the spins is small, and the sign of the moment is a question about the susceptibilities of one ion.

\begin{thm}\label{near}
Near $T_c$ the winner is given by the sign of
\[
 \chi_J(T_c)+(1+2r)\chi(T_c) ,
\]
where $\chi$ and $\chi_J$ are the derivatives of $\langle S_z\rangle$ and $\langle J_z\rangle$ with respect to $h$, at $h=0$, for one ion in the crystal field. The spin wins when this number is positive, and the orbit wins when it is negative. In a cubic crystal it does not depend on the direction of the magnetization, and we have
\[
 r_1=-\frac12\left(1+\frac{\chi_J(T_c)}{\chi(T_c)}\right)
\]
as value of $r$ where the winner changes.
\end{thm}

\begin{proof}
When $T\to T_c$ we have $h\to0$, the order being continuous, and so $\langle S_z\rangle\simeq\chi h$ and $\langle J_z\rangle\simeq\chi_Jh$, which gives the first assertion. In a cubic crystal the susceptibilities are tensors of rank 2 which are invariant under the cubic group, and so they are scalars. The last formula is clear.
\end{proof}

When $r$ and the crystal field are fixed, the temperature where the above number vanishes is called crossover temperature. White and Van Vleck computed it in~\cite{WV}, for a free ion at $r=0$, and the crystal field was added by De Wijn, van Diepen and Buschow~\cite{WDB}, by Malik, Wallace and Vijayaraghavan~\cite{MWV}, and by Bowden and McCann~\cite{BM}. For SmAl$_2$ the program \texttt{recipe.py} gives $253$--$276$ K for the ion alone, and $135$--$141$ K when adding the metal, just above the Curie temperature. So the orbit still wins near $T_c$, but not by much. According to~\cite{AIM}, this explains an old controversy about the resonance of Al in SmAl$_2$.

\section{The locking of spin and orbit}

We want to understand where the windows come from. The biggest energy is the spin-orbit coupling, with the distance between the first 2 levels being $1505$ K, and so it is natural to let $\lambda\to\infty$. We first do this for a general lattice, with no mean field approximation. Consider the Hamiltonian
\[
 H=\lambda\sum_iL_i\cdot S_i+\sum_iV_i-\sum_{i\neq j}K_{ij}S_i\cdot S_j ,
\]
where the sums are over the ions of a finite lattice, $V_i$ are any crystal fields, and $K_{ij}=K_{ji}$ are any exchange forces. The magnetization is the average of the operator
\[
 M=\sum_iL_i+(2+2r)S_i ,
\]
in the thermal state at a given temperature, with a small field on the boundary, acting on the spins, which chooses a direction. Without it all the averages are $0$, because of the symmetry. We denote by $J$ the average of $\sum_iL_i+S_i$ in the same state.

\begin{thm}\label{lock}
When $\lambda\to\infty$, with the other parameters, the temperature and the lattice being fixed, we have
\[
 M=\frac27(1-5r)J .
\]
So for $r=\frac15$ the magnetization vanishes at all the temperatures, and for $r\neq\frac15$ it vanishes only when $J$ does.
\end{thm}

\begin{proof}
When $\lambda\to\infty$ the thermal state is concentrated on the subspace where all the ions are in the level $J=\frac52$. On this level any vector operator is proportional to $J_i$, by the Wigner-Eckart theorem, and we have
\[
 S_i=(g-1)J_i ,\qquad L_i=(2-g)J_i ,\qquad g=\frac27 .
\]
So in this subspace we have $M=\sum_i(1+(1+2r)(g-1))J_i=\frac27(1-5r)\sum_iJ_i$, as operators. The crystal field and the exchange modify the state, but not this relation.
\end{proof}

In other words, the spin and the orbit are locked, and the battle has the same winner everywhere, which is the orbit for $r<\frac15$, and the spin for $r>\frac15$. This is true in particular for a strong crystal field, as long as it is weaker than $\lambda$. So all the magnets in the previous section, having a window, and a winner which changes with the temperature, are due to the corrections to this theorem.

What happens exactly at $r=\frac15$? Here the limiting magnet has no magnetization at all, at any temperature, but it is still ordered. Let us see what its properties are, in the absence of a crystal field. We add a magnetic field $B$, in K for one Bohr magneton, and the energy is then $H-B\cdot M$.

\begin{prop}\label{wave}
Assume that there is no crystal field, and that $K_{ij}\geq0$. When $\lambda\to\infty$ the magnet becomes a Heisenberg ferromagnet with spins $\frac52$, exchange $\frac{25}{49}K_{ij}$ and magnetic field $\frac27(1-5r)B$. In particular the energies of the spin waves, for an infinite periodic lattice, with one ion in each cell, are
\[
 \omega(q)=\frac{125}{49}\sum_jK_{0j}\left(1-\cos q\cdot r_j\right)+\frac27|1-5r|B ,
\]
with $r_j$ being the positions of the ions. At $r=\frac15$ they do not depend on $B$.
\end{prop}

\begin{proof}
The first assertion follows from $S_i=-\frac57J_i$, and from the formula for $M$. For a Heisenberg ferromagnet with the energy $-2K'$ for each pair, and with spins $J=\frac52$, the states with one spin wave are exact eigenvectors, with energy $2K'J\sum_j(1-\cos q\cdot r_j)$ above the ground state, and with $K'=\frac{25}{49}K$ we get the formula.
\end{proof}

So at $r=\frac15$ we have an invisible magnet. For a 3-dimensional lattice, and for forces between neighbors, it has spin waves with energy of order $q^2$, as any ferromagnet, and not of order $q$, as the antiferromagnets, so for instance its specific heat is of order $T^{3/2}$ at low temperatures. But a magnetic field does nothing to it. For real samarium this is only approximate, but something exact remains at the compensation temperature.

\begin{thm}\label{torque}
Assume that there is no crystal field, let $\lambda$ be arbitrary, and consider a magnet in a thermal state of $H$, which is ordered in a certain direction. When a uniform magnetic field $B$ is turned on, the total angular momentum satisfies $\frac{dJ}{dt}=\frac1\hbar\,M\times B$ at the initial time. So if the magnet has no magnetization the field exerts no torque on it, although its angular momentum is not $0$. In general, when $M$ and $J$ are parallel, the magnet starts to turn around $B$ with the frequency of a moment having the $g$-factor $M/J$, and this number changes its sign at the compensation temperature.
\end{thm}

\begin{proof}
Without crystal field the operator $J=\sum_iL_i+S_i$ commutes with $H$. Since the operator $M$ is a vector, its commutator with the components of $J$ is given by the usual formula, and the Heisenberg equation for the energy $H-B\cdot M$ gives the result. The magnetization vanishes, and the angular momentum does not, because we have $M=J+(1+2r)\sum_iS_i$, and the spins are ordered.
\end{proof}

We should mention that this is only about the initial time, and only about $J$. Inside the ions the field pulls on $L$ and on $S$ in different ways, and the same computation gives $\frac{dM}{dt}=\frac1\hbar(2+2r)(1+2r)S\times B$, at a compensation temperature. So a small magnetization will appear, and the magnet will feel the field at the second order. Still, this distinguishes the magnets of samarium from the antiferromagnets, where the magnetization and the angular momentum vanish at the same time. With a crystal field there is an additional torque, coming from the crystal, which holds the spins along the easy axis. We have seen this in section 2, where the field needed for turning the magnet is of order $1/M$.

\section{The mixing by the crystal field}

We compute now the first correction to the locking, in the mean field theory. The crystal field acts in 2 ways. It splits the level $J=\frac52$, and it mixes it with the level $J=\frac72$. The exchange mixes these 2 levels too. We work to first order in $1/\lambda$, but we allow the crystal field to be as strong as we want compared with the temperature.

Let $P$ and $Q$ be the projections on the levels $J=\frac52$ and $J=\frac72$, and let $n$ be the direction of the magnetization. We consider the following operators on the level $J=\frac52$, which has dimension 6,
\[
 N=-J_n ,\qquad W=2PS_nQS_nP ,\qquad Y=P(S_nQV+VQS_n)P .
\]
The leading order Hamiltonian of an ion is $PVP-\frac57hN$, with the spin being $S_n=\frac57N$, and the exchange field is $h=\frac57j\langle N\rangle$.

\begin{prop}\label{first}
To first order in $1/\lambda$, with $D=\frac72\lambda$, we have
\[
 R(T)=\frac15-\frac{49}{50D}\cdot\frac{h\langle W\rangle-\langle Y\rangle}{\langle N\rangle}
\]
where the averages are computed on the level $J=\frac52$, with the leading order Hamiltonian.
\end{prop}

\begin{proof}
By perturbation theory the operator $S_n$ becomes, on the level $J=\frac52$,
\[
 \frac57N-\frac1D\,P\left(S_nQ(V-hS_n)+(V-hS_n)QS_n\right)P=\frac57N+\frac{hW-Y}D ,
\]
while $J_n$ has no correction, because it does not mix the levels. The Hamiltonian has a correction too, which changes the state, but at first order this does not change the ratio $\langle J_n\rangle/\langle S_n\rangle$, because at leading order this ratio is the same in all the states. Now the moment vanishes when $(1+2r)\langle S_n\rangle=\langle N\rangle$, and by solving this equation we get the formula.
\end{proof}

We take now a cubic crystal. By computing the matrices, with the program \texttt{mixing.py}, we find that the distance between $\Gamma_8$ and $\Gamma_7$ is
\[
 \delta=\frac{208}{231}A_4 ,
\]
with $\Gamma_7$ being the lowest one for $A_4>0$, and that $A_6$ does not act on the level $J=\frac52$, as it is well-known, but it contributes to $Y$. So the field of order 6 acts only by mixing. The operator $W$ is diagonal when $n$ is the quantization axis, with entries
\[
 W_m=\frac{15}{49}\left(\frac{49}4-m^2\right) ,\qquad m=\pm\frac52,\pm\frac32,\pm\frac12 .
\]

Near the Curie temperature everything can be computed explicitly. Let us denote $x=\delta/T_c$, and
\[
 E=e^{-x} ,\qquad G=\frac{1-e^{-x}}x ,\qquad Z=1+2e^{-x} .
\]

\begin{thm}\label{cubic}
In the mean field theory, in a cubic crystal, and to first order in $1/\lambda$, the value of $r$ where the winner near $T_c$ changes is
\[
 r_1=\frac15-\frac{7T_c}{25\lambda\chi}(4-\alpha-\beta) ,
\]
where the numbers $\chi,\alpha,\beta$ are given by the formulas
\[
 \chi=\frac1Z\left(\frac{25}{36}+\frac{65}{18}E+\frac{40}9G\right) ,\quad\alpha=\frac{200\,x}{693\,Z}\left(6E-5-G\right) ,\quad\beta=\frac{1088000\,A_6}{297297\,ZT_c}\left(1+E-2G\right) ,
\]
with $\chi$ being the susceptibility of White and Van Vleck for the level $J=\frac52$ in the crystal field.
\end{thm}

\begin{proof}
Near $T_c$ the field $h$ is small. The average of $W$ at $h=0$ is its trace divided by 6, which is $\frac{20}7$, because $W$ is a sum of a scalar and of an operator of rank 2, whose average vanishes in a cubic crystal, even if the 6 states do not have the same weight. The averages of $N$ and $Y$ are $\frac57h$ multiplied by their susceptibilities, $\chi_N$ and $\chi_Y$. These are sums of 3 terms, coming from $\Gamma_7$, from $\Gamma_8$, and from the pairs of states in $\Gamma_7$ and $\Gamma_8$, with the temperature dependence being respectively $1$, $E$ and $G$, divided by $ZT_c$. The constants are traces of products of matrices, and they can be computed exactly, as we did with the program \texttt{traces.py}. By using $P_7,P_8$ for the projections on $\Gamma_7,\Gamma_8$, and $Y=\delta Y_\delta+A_6Y_6$, they are as follows.
\begin{center}\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|c|c|c|}\hline
$B$&$\frac12Tr(P_7NP_7B)$&$\frac12Tr(P_8NP_8B)$&$Tr(P_7NP_8B)$\\\hline
$N$&$25/36$&$65/18$&$40/9$\\\hline
$\frac{693}{200}Y_\delta$&$-5$&$6$&$-1$\\\hline
$\frac{297297}{1088000}Y_6$&$1$&$1$&$-2$\\\hline
\end{tabular}
\end{center}
The first line gives $T_c\chi_N=\chi$, and the other 2 lines give $\chi_Y=\alpha+\beta$. By replacing in Proposition~\ref{first} we get the result.
\end{proof}

For $\delta=0$ and $A_6=0$ we have $\chi=\frac{35}{12}$ and $\alpha=\beta=0$, and we get $\frac15-r_1=\frac{48}{125}\cdot\frac{T_c}\lambda$. For $A_6=0$ and for a small splitting we have
\[
 \frac{\lambda}{T_c}\left(\frac15-r_1\right)=\frac{48}{125}+\frac{176}{2625}\left(\frac{\delta}{T_c}\right)^2+\ldots
\]
and so the crystal field helps the spin near $T_c$, for both signs of $\delta$. This agrees with the result of Bowden and McCann~\cite{BM}, that the cubic fields lower the crossover temperature. We checked the formula in the theorem against the complete ion, with $\lambda$ multiplied by 20, with the program \texttt{field\_window.py}, and the errors are of the expected size.

The value $r_0$ at zero temperature comes from Proposition~\ref{first} too, in the ground state, which now depends on the direction $n$. We take the direction with the smallest energy, which for $A_6=0$ is $001$ for $\delta\leq0$ and $111$ for $\delta>0$. The result, obtained with \texttt{field\_map.py}, is in the picture below, with the numbers $(\frac15-r)\lambda/T_c$ for $r_0$ in magenta and for $r_1$ in blue.

In this range the window is the widest when there is no splitting, with the width being $0.137$, and it almost closes when $\delta$ is around $2T_c$. For $\delta$ below $-1.8T_c$, approximately, the 2 curves are in the opposite order, and so the window is reversed, with the spin winning at zero temperature, and with the orbit winning near $T_c$. This explains qualitatively the results in section 3. For SmZn we have $\delta=1.1$--$1.6\,T_c$, and the window is narrow. For SmAl$_2$ the splitting is smaller for the first 2 sets of parameters, and $A_6$, which is big, keeps the window open. But this is only a first order computation, and for the real compounds the corrections, of order $\delta/\lambda$, are not small. For instance for SmZn we get $r_0=0.054$, instead of $0.098$.
\begin{center}
\begin{tikzpicture}[x=1.45cm,y=5.2cm,font=\small]
\fill[magenta!12]plot coordinates{(-3,0.752) (-2.5,0.6623) (-2,0.5737) (-1.5,0.4867) (-1,0.4024) (-0.5,0.3222) (-0.25,0.2839) (0,0.2469) (0.25,0.2748) (0.5,0.3106) (0.75,0.3548) (1,0.4075) (1.25,0.4686) (1.5,0.5374) (1.75,0.6133) (2,0.6951) (2.5,0.8728) (3,1.064)}--plot coordinates{(3,1.073) (2.5,0.8726) (2,0.6989) (1.75,0.6244) (1.5,0.5593) (1.25,0.5042) (1,0.4596) (0.75,0.4256) (0.5,0.402) (0.25,0.3883) (0,0.384) (-0.25,0.388) (-0.5,0.3994) (-1,0.44) (-1.5,0.4976) (-2,0.5655) (-2.5,0.6391) (-3,0.715)}--cycle;
\draw[->](-3.2,0)--(3.3,0)node[right]{$\delta/T_c$};\draw[->](0,0)--(0,1.12);
\foreach\x in{-3,-2,-1,1,2,3}\draw(\x,.015)--(\x,-.015)node[below]{$\x$};\node[below]at(0,-.015){$0$};
\foreach\y in{.5,1}\draw(.05,\y)--(-.05,\y)node[left]{$\y$};
\draw[magenta,thick]plot coordinates{(-3,0.752) (-2.5,0.6623) (-2,0.5737) (-1.5,0.4867) (-1,0.4024) (-0.5,0.3222) (-0.25,0.2839) (0,0.2469) (0.25,0.2748) (0.5,0.3106) (0.75,0.3548) (1,0.4075) (1.25,0.4686) (1.5,0.5374) (1.75,0.6133) (2,0.6951) (2.5,0.8728) (3,1.064)};\draw[blue,thick]plot coordinates{(-3,0.715) (-2.5,0.6391) (-2,0.5655) (-1.5,0.4976) (-1,0.44) (-0.5,0.3994) (-0.25,0.388) (0,0.384) (0.25,0.3883) (0.5,0.402) (0.75,0.4256) (1,0.4596) (1.25,0.5042) (1.5,0.5593) (1.75,0.6244) (2,0.6989) (2.5,0.8726) (3,1.073)};
\draw[<-](.1,.33)--(1.3,.2)node[right]{window};
\end{tikzpicture}
\end{center}

Let us also mention that, near the points where the window closes, the function $R$ is not always monotone. In this case there can be 2 compensation temperatures, but only for $r$ in a very small interval. This is related to a remark in~\cite{MWV}, where several crossover temperatures were found, for an ion in a fixed exchange field.

What happens for a very strong splitting? For $\delta>0$ we are left with the doublet $\Gamma_7$, and here the spin and orbit are locked again.

\begin{thm}\label{doublet}
In the situation of Proposition~{\rm\ref{first}}, when $\delta/T_c\to+\infty$ with $A_6/\delta$ being bounded, the numbers $(R(T)-\frac15)\lambda/T_c$ with $0<T<T_c$ differ between them by at most a constant times $T_c/\delta$. So the window closes, compared with its usual size, which is of order $T_c/\lambda$.
\end{thm}

\begin{proof}
Let $b=\frac57h$, so that the leading Hamiltonian is $PVP-bN$, with $b=\frac{25}{49}j\langle N\rangle$ and with $j$ being of order $T_c$. By cubic symmetry the operators $Y$ and $N$ are proportional on the doublet $\Gamma_7$, so there is a number $y$, of order $\delta$, such that $X=Y-yN$ vanishes on $\Gamma_7$. The field mixes $\Gamma_7$ with $\Gamma_8$, and to first order in $b/\delta$ the operator $X$ becomes on the 2 lowest states an operator which is linear in $b$, with a coefficient of order $1$. This operator contains a product of $X$ and $N$, which are both odd under time reversal, so it is even, and on a doublet it must be a scalar. So the average of $X$ on the 2 lowest states is $cb$, with an error of order $b^2/\delta$, and the contribution of the other states is odd in $b$, and so at most of order $|b|(1+\delta/T)e^{-\delta/(2T)}$, which is exponentially small, even after dividing by $\langle N\rangle$. In the same way $\langle W\rangle=\frac{20}7$, with an error of order $b/\delta$. By replacing in Proposition~\ref{first}, and since $b/\langle N\rangle$ does not depend on the temperature, we obtain a constant, with an error of order $T_cb/\delta$, multiplied by $1/\lambda$. Since $b$ is at most of order $T_c$, this gives the result.
\end{proof}

Here the limit $\lambda\to\infty$ is taken first, and so $\delta$ must be small compared to $\lambda$. The closing is quite slow. With $A_6=0$, after almost closing around $\delta=2T_c$, the window opens again, and its width, divided by $T_c/\lambda$, is $0.22$, $0.18$, $0.12$ and $0.07$ for $\delta/T_c=12,20,40,80$, as computed with \texttt{formula.py}. When the quartet $\Gamma_8$ is the lowest there is no such locking, and the reversed window becomes wider and wider.

\section{Magnets without crystal field}

We remove now the crystal field. This is a good approximation when $\delta$ and $A_6$ are small compared with $T_c$. Here we can compute everything by hand, to first order, and with a computer in general. Let us start with the crossover temperature, in the approximation of White and Van Vleck, where only $J=\frac52$ and the first order mixing with $J=\frac72$ are considered.

\begin{prop}\label{metal}
Without crystal field, and in the approximation of White and Van Vleck, the crossover temperature is $T_0=\frac{35}{48}\lambda$ for $r=0$, and with the metal it becomes
\[
 T_0(r)=\frac{1-5r}{1+2r}\,T_0
\]
for $0\leq r<\frac15$. For $r\geq\frac15$ there is no crossover, and the spin wins near $T_c$, for any $T_c$.
\end{prop}

\begin{proof}
On the level $J=\frac52$ we have $\langle J_z^2\rangle=\frac{35}{12}$, and $S_z=-\frac57J_z$. By adding the contribution of the mixing, which is $\frac{20}7\cdot\frac2{7\lambda}=\frac{40}{49\lambda}$, we obtain
\[
 \chi_J=-\frac{25}{12T} ,\qquad\chi=\frac{125}{84T}+\frac{40}{49\lambda} .
\]
By Theorem~\ref{near} the crossover is at $\chi_J+(1+2r)\chi=0$, which gives
\[
 \frac{40(1+2r)}{49\lambda}=\frac{25}{42T}(1-5r)
\]
and this is the formula in the statement.
\end{proof}

We have $T_0=314$ K. This computation uses only 2 levels, but the ion has 6 levels, which are all populated a bit at such temperatures. Here is the result for the complete ion.

\begin{thm}\label{cross}
For the complete ion, without crystal field, and for any $0\leq r<\frac15$, there is a temperature $T_*(r)$ such that the spin wins near $T_c$ when $T_c>T_*(r)$, and the orbit wins near $T_c$ when $T_c<T_*(r)$. For $r\geq\frac15$ the spin always wins near $T_c$. We have $T_*(0)=0.738507\ldots\lambda$.
\end{thm}

\begin{proof}
Let $J_i=\frac52+i$ with $i=0,\ldots,5$, and $C_i=J_i(J_i+1)$, $d_i=2J_i+1$, $e_i=\frac12(C_i-\frac{35}4)$. The levels are $\lambda e_i$, up to a constant. On the level $J_i$ we have $S_z=a_iJ_z$, with $a_i=(C_i-\frac{85}4)/(2C_i)$, and $S_z$ connects only the neighboring levels. Let $Q_i$ be twice the trace of $\Pi_iS_z\Pi_{i+1}S_z$, where $\Pi_i$ is the projection on the level $J_i$. With $x=\lambda/T$, $u=1+2r$ and $Z=\sum_id_ie^{-xe_i}$, the derivative of the thermal averages at $h=0$ gives $ZT(\chi_J+u\chi)=F(x)$, where
\[
 F(x)=\sum_{i=0}^5D_ie^{-xe_i}+u\sum_{i=0}^4Q_i\int_0^1e^{-x((1-v)e_i+ve_{i+1})}dv ,\qquad D_i=\frac13d_iC_ia_i(1+ua_i) .
\]
We have $a_0=-\frac57$, $a_1=-\frac{11}{63}$, and $a_i>0$ for $i\geq2$. So in the derivative $F'(x)$ only the term with $D_1$ can be positive. But $D_1\geq-\frac{1144}{189}$ for $u\geq1$, and $Q_0=\frac{120}7$, so this term is dominated by the one with $Q_0$,
\[
 F'(x)\leq e_1e^{-xe_1}\left(\frac{1144}{189}-\frac{60u}7\right)<0 .
\]
So $F$ is strictly decreasing. We have $F(0)=(1+u)Tr(S_z^2)>0$, and for $x\to\infty$ the limit is $D_0=-\frac{25}7(1-5r)$. So for $r<\frac15$ there is a unique zero, and for $r\geq\frac15$ there is none. By Theorem~\ref{near} this gives the result, and the number $T_*(0)$ is computed with \texttt{crossover.py}.
\end{proof}

For $\lambda=430$ K we have $T_*(0)=317.56$ K, and we will write $T_*$ for this number. The metal lowers the crossover temperature very quickly. Here are some values, compared with the formula in Proposition~\ref{metal}, which is very precise.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|c|c|}\hline
$r$&0&0.02&0.05&0.1&0.15&0.19\\\hline
$T_*(r)$&318 K&273 K&214 K&131 K&60 K&11 K\\\hline
$T_0(r)$&314 K&271 K&214 K&131 K&60 K&11 K\\\hline
\end{tabular}
\end{center}

We can find now the window, and prove Theorem~\ref{B}.

\begin{thm}\label{window}
Without crystal field, and to first order in $t=T_c/T_0$, we have
\[
 R(T)=\frac15-\frac{7t}{25}\cdot\frac{\frac{49}4-\langle m^2\rangle}{\frac{28}3} ,
\]
where $\langle m^2\rangle$ is the average of $J_z^2$ in the mean field theory for the spins $J=\frac52$, at the temperature $T$. This function is strictly decreasing, and the window is
\[
 \frac15-\frac{7t}{25}<r<\frac15-\frac{9t}{50} .
\]
In this window the compensation temperature is unique.
\end{thm}

\begin{proof}
By Proposition~\ref{first} with $V=0$, we have to compute $h\langle W\rangle/\langle N\rangle$, with $h=\frac57j\langle N\rangle$. At leading order $j\chi(T_c)=1$ gives $j=\frac{84}{125}T_c$, and by using the formula of $W_m$ we get
\[
 \frac15-R(T)=\frac{49}{50}\cdot\frac2{7\lambda}\cdot\frac57\cdot\frac{84\,T_c}{125}\cdot\frac{15}{49}\left(\frac{49}4-\langle m^2\rangle\right) .
\]
When all the 6 states have the same weight, $\langle m^2\rangle=\frac{35}{12}$, and the last parenthesis is $\frac{28}3$. The constant is then $\frac{48}{125}\cdot\frac{T_c}\lambda=\frac{7t}{25}$, and this proves the formula. At $T_c$ we obtain the first bound. At zero temperature we have $m^2=\frac{25}4$, and the last fraction is $6\cdot\frac3{28}=\frac9{14}$, which gives the second bound. Finally, the weight of the states $\pm m$ is proportional to $\cosh(zm)$, with $z=\frac{5h}{7T}$, and so $\langle m^2\rangle$ is strictly increasing in $z$, its derivative being the covariance of the increasing functions $m^2$ and $m\tanh(zm)$ of $|m|$. On the other hand the Brillouin function of the spin $\frac52$, divided by $z$, is strictly decreasing in $z$, and so $z$ decreases when $T$ increases, in the mean field theory. So $R$ is strictly decreasing.
\end{proof}

So the whole effect comes from a small thing, namely the fact that the states with big $|m|$ are mixed less. If all the numbers $W_m$ were equal, the ratio between spin and orbit would be the same at all the temperatures, exactly as in the locking theorem. The program \texttt{firstorder.py} compares the above formula with the complete ion, and the difference is smaller than $0.17\,t^2$, for the 3 values of $j$ that we tried. It computes also the window for big values of $T_c$, with all the levels, and here is the result.
\begin{center}
\begin{tikzpicture}[x=.0165cm,y=19cm,font=\small]
\fill[magenta!12]plot coordinates{(0,.2) (6,0.1966) (15,0.1917) (31,0.1837) (47,0.1762) (64,0.169) (101,0.1558) (140,0.1438) (207,0.1282) (282,0.115) (364,0.1037) (450,0.094) (568,0.0832) (717,0.0723)}--(717,0)--(318,0)--plot coordinates{(318,0.0) (282,0.016) (207,0.0541) (140,0.0937) (101,0.1203) (64,0.1468) (47,0.1601) (31,0.1734) (15,0.1867) (6,0.1947) (0,.2)}--cycle;
\draw[->](0,0)--(760,0)node[right]{$T_c$ (K)};\draw[->](0,0)--(0,.23)node[above]{$r$};
\foreach\x in{200,400,600}\draw(\x,.003)--(\x,-.003)node[below]{$\x$};
\foreach\y in{.1,.2}\draw(6,\y)--(-6,\y)node[left]{$\y$};
\draw[magenta,thick]plot coordinates{(0,.2) (6,0.1966) (15,0.1917) (31,0.1837) (47,0.1762) (64,0.169) (101,0.1558) (140,0.1438) (207,0.1282) (282,0.115) (364,0.1037) (450,0.094) (568,0.0832) (717,0.0723)};\draw[blue,thick]plot coordinates{(0,.2) (6,0.1947) (15,0.1867) (31,0.1734) (47,0.1601) (64,0.1468) (101,0.1203) (140,0.0937) (207,0.0541) (282,0.016) (318,0.0)};
\node at(420,.165){spin wins};\node at(85,.05){orbit wins};\node at(430,.045){zero magnetization at some $T<T_c$};
\end{tikzpicture}
\end{center}

In all the cases in the picture the function $R$ is decreasing, on the grid where we computed it, and so the magnets with a compensation temperature should be exactly those between the 2 curves. The lower curve is the crossover $T_c=T_*(r)$, and it reaches $r=0$ at $T_*=318$ K. The upper curve never reaches $r=0$, and the reason for this will be explained in the next section.

\section{Magnets with no metallic part}

We remove now the last ingredient, which is the metal, so we take $r=0$. We are left with the spins, the orbits, the spin-orbit coupling and the exchange, and our goal is to prove Theorem~\ref{C}. We use the mean field theory, with the Hamiltonian $H_h=\lambda L\cdot S-hS_z$ for the complete ion, having $66$ states. Let $s(h,T)$ be the average of $S_z$, and $M(h,T)$ be the average of $J_z+S_z$. The field in the magnet is the solution $h>0$ of the equation $h=js(h,T)$.

\begin{thm}\label{order}
For any $T>0$ the function $s(h,T)/h$ is strictly decreasing in $h>0$, and the susceptibility $\chi(T)$ is strictly decreasing in $T$. So there is a unique $T_c$ with $j\chi(T_c)=1$. For $T<T_c$ the equation $h=js(h,T)$ has a unique solution $h>0$, which is continuous in $T$, and goes to $0$ at $T_c$. For $T\geq T_c$ there is no solution.
\end{thm}

\begin{proof}
We first rotate $L$ by $180$ degrees around the axis $y$. The Hamiltonian becomes
\[
 H_h=-\lambda(L_xS_x-L_yS_y+L_zS_z)-hS_z ,
\]
which is a Heisenberg model where the coupling along $z$ is ferromagnetic, and at least as big as the other 2 couplings, in absolute value. We can write $L$ and $S$ as sums of 10 and 5 spins $\frac12$, with very strong ferromagnetic forces inside each of the 2 groups. So we can use the theorem of Suzuki and Fisher~\cite{SF}, which extends the one of Lee and Yang, by adding a very small field on $L$ too, and then take the limits. We obtain that the partition function $Z(h)=Tr(e^{-H_h/T})$, as a function of a complex number $h$, has all its zeros on the imaginary axis. This function is even, and it is entire, of exponential type, so if $\pm iy_k$ are its zeros we have
\[
 Z(h)=Z(0)\prod_k\left(1+\frac{h^2}{y_k^2}\right) ,\qquad\frac{s(h,T)}h=\frac Th\cdot\frac{Z'(h)}{Z(h)}=2T\sum_k\frac1{h^2+y_k^2} .
\]
Thus $s(h,T)/h$ decreases strictly, from $\chi(T)$ to $0$. Regarding now $\chi$, with the notations in the proof of Theorem~\ref{cross}, and with $B_i=\frac13d_iC_ia_i^2$ and $q_i=Q_i/(J_i+1)$, $q_{-1}=0$, we have
\[
 \lambda Z\chi=\sum_{i=0}^5(xB_i+q_i-q_{i-1})e^{-xe_i} .
\]
The derivative of each term is $(P_i-B_iy)e^{-y}$, with $y=xe_i$ and $P_i=B_i-e_i(q_i-q_{i-1})$. These are explicit rational numbers, and we have $P_0=\frac{125}{14}$, $-3<P_1<-B_1$, and $P_i>2B_i$ for $i\geq2$, with the sum of these $B_i$ being at most $63$, as checked with \texttt{crossover.py}. By minimizing each term we find that the derivative is at least $\frac{125}{14}-3-63e^{-3}>0$. Since $Z$ is decreasing in $x$, we conclude that $\chi$ is strictly increasing in $x$, from $0$ to $\infty$. The assertions about $h$ follow from this.
\end{proof}

So there is exactly one ordered state at each $T<T_c$, and there are no jumps. We look now at the 2 ends. Near $T_c$ we already know who wins, from Theorem~\ref{cross}, and we are left with the zero temperature.

\begin{prop}\label{zero}
For any $h>0$ the ground state of $H_h$ is unique, it has $J_z=-\frac52$, and its moment satisfies $M<0$. So at zero temperature the orbit wins, no matter how strong the exchange is.
\end{prop}

\begin{proof}
Let $E_m$ be the smallest energy for $J_z=m$. If we multiply the states by $(-1)^{L_z}$, the nonzero coefficients of $H_h$ outside the diagonal become negative, and so the lowest state $v_m$ is unique, with strictly positive coefficients. Since $J^+$ commutes with $L\cdot S$, and $S^+$ has positive coefficients, which connect $v_m$ to $v_{m+1}$, we have
\[
 (E_{m+1}-E_m)\langle v_{m+1},J^+v_m\rangle=-h\langle v_{m+1},S^+v_m\rangle\neq0 .
\]
So $E_m$ and $E_{m+1}$ are different for all $h>0$, and their order does not depend on $h$. For small $h$ the energies increase with $|m|$ for $|m|\geq\frac52$, and for $|m|\leq\frac52$ they are $\frac57hm$, up to a constant, and to first order in $h$. So the smallest one is at $m=-\frac52$, and there we have $M=-\frac52+\langle S_z\rangle<0$, because this state contains vectors with $S_z<\frac52$ too.
\end{proof}

Here is now our main result about the ideal magnets, which proves Theorem~\ref{C}.

\begin{thm}\label{exist}
In the mean field theory, with $r=0$ and without crystal field, the orbit wins at low temperature. So if $T_c>T_*$ the magnetization vanishes at some temperature $0<T<T_c$, where the spins are ordered.
\end{thm}

\begin{proof}
At zero temperature the spin of the ion is at least $\frac{25}{14}$, for any $h>0$, because it increases with $h$, and this is its limit for $h\to0$. So for a fixed field $h_0<\frac{25}{14}j$ we have $js(h_0,T)>h_0$ for $T$ small, and by Theorem~\ref{order} the field in the magnet is then between $h_0$ and $\frac52j$. For $T\to0$ the function $M(h,T)$ converges to the moment of the ground state, uniformly for such fields, and this moment is negative by Proposition~\ref{zero}. So the orbit wins at low temperature. By Theorem~\ref{cross} the spin wins near $T_c$, when $T_c>T_*$. By continuity the magnetization vanishes somewhere in between.
\end{proof}

Here is the magnetization for several Curie temperatures, computed with \texttt{curves.py}. From bottom to top we have $T_c=125,300,400,600$ K, and the curve for $300$ K, which is just below $T_*$, is in blue.
\begin{center}\begin{tikzpicture}[x=8cm,y=3.6cm,font=\small]
\draw[->](0,-.66)--(0,.28)node[above]{$M$};\draw[->](0,0)--(1.08,0)node[right]{$T/T_c$};
\foreach\y in{-.6,-.4,-.2,.2}\draw(.008,\y)--(-.008,\y)node[left]{$\y$};
\foreach\x in{.5,1}\draw(\x,.015)--(\x,-.015)node[below right]{$\x$};
\draw[magenta,thick]plot coordinates{(0.000,-0.5716) (0.050,-0.5716) (0.100,-0.5713) (0.150,-0.5689) (0.200,-0.5622) (0.250,-0.5511) (0.300,-0.5365) (0.350,-0.5190) (0.400,-0.4992) (0.450,-0.4774) (0.500,-0.4539) (0.550,-0.4287) (0.600,-0.4017) (0.650,-0.3730) (0.700,-0.3422) (0.750,-0.3091) (0.800,-0.2732) (0.850,-0.2334) (0.900,-0.1877) (0.950,-0.1305) (0.980,-0.0816) (0.995,-0.0406) (0.999,-0.0181) (1,0)};
\draw[blue,thick]plot coordinates{(0.000,-0.4582) (0.050,-0.4582) (0.100,-0.4571) (0.150,-0.4496) (0.200,-0.4341) (0.250,-0.4122) (0.300,-0.3862) (0.350,-0.3574) (0.400,-0.3268) (0.450,-0.2953) (0.500,-0.2633) (0.550,-0.2312) (0.600,-0.1994) (0.650,-0.1683) (0.700,-0.1382) (0.750,-0.1096) (0.800,-0.0828) (0.850,-0.0582) (0.900,-0.0363) (0.950,-0.0177) (0.980,-0.0081) (0.995,-0.0033) (0.999,-0.0014) (1,0)};
\draw[magenta,thick]plot coordinates{(0.000,-0.4145) (0.050,-0.4145) (0.100,-0.4124) (0.150,-0.4009) (0.200,-0.3793) (0.250,-0.3509) (0.300,-0.3181) (0.350,-0.2830) (0.400,-0.2467) (0.450,-0.2101) (0.500,-0.1738) (0.550,-0.1385) (0.600,-0.1047) (0.650,-0.0731) (0.700,-0.0442) (0.750,-0.0185) (0.800,0.0032) (0.850,0.0199) (0.900,0.0303) (0.950,0.0314) (0.980,0.0236) (0.995,0.0127) (0.999,0.0058) (1,0)};
\draw[magenta,thick]plot coordinates{(0.000,-0.3472) (0.050,-0.3472) (0.100,-0.3420) (0.150,-0.3214) (0.200,-0.2877) (0.250,-0.2465) (0.300,-0.2015) (0.350,-0.1549) (0.400,-0.1084) (0.450,-0.0632) (0.500,-0.0202) (0.550,0.0197) (0.600,0.0557) (0.650,0.0871) (0.700,0.1130) (0.750,0.1327) (0.800,0.1450) (0.850,0.1483) (0.900,0.1394) (0.950,0.1115) (0.980,0.0754) (0.995,0.0389) (0.999,0.0175) (1,0)};
\node[left]at(-.16,.14){spin wins};\node[left]at(-.16,-.3){orbit wins};
\end{tikzpicture}\end{center}

What about the uniqueness of the zero? For this purpose we come back to the function $R(T)$ from section 3, and to an arbitrary $r$. The numbers $s/h$ and $J/h$, where $J=\langle J_z\rangle$, are functions of $(h^2,T)$, and a magnet with exchange $j$ is described by the curve $s/h=1/j$. We will use a computer, with all the errors being controlled.

\begin{thm}\label{mono}
In the mean field theory, without crystal field, and for $T_c\leq1390$ K, the function $R(T)$ is strictly decreasing for $\frac\lambda6\leq T<T_c$. So for any $r\geq0$ there is at most one compensation temperature in this interval, which starts at $72$ K.
\end{thm}

\begin{proof}
We take $\lambda=1$, and $\beta=1/T$, $u=h^2$, and we denote by $X=J/h$ and $Y=s/h$ the above functions. On the curve of the magnet we have $R=-\frac12-\frac j2X$, so we must show that $X$ increases with $T$. By Theorem~\ref{order} we have $Y_u<0$, and by computing the derivative along the curve $Y=1/j$, what we need is the inequality $X_uY_\beta-X_\beta Y_u<0$. The functions
\[
 Z=\sum_{k=0}^\infty\frac{(-\beta)^k}{k!}Tr(H_h^k) ,\qquad a=\frac1h\sum_{k=0}^\infty\frac{(-\beta)^k}{k!}Tr(J_zH_h^k)
\]
are power series in $u$ and $\beta$, with rational coefficients. We have $X=a/Z$ and $Y=2Z_u/(\beta Z)$, and so
\[
 \frac{\beta^2Z^4}2(X_uY_\beta-X_\beta Y_u)=(a_uZ-aZ_u)\left(\beta(Z_{u\beta}Z-Z_uZ_\beta)-Z_uZ\right)-\beta(a_\beta Z-aZ_\beta)(Z_{uu}Z-Z_u^2) .
\]
For $T_c\leq1390$ K we have $j<\frac65$, and so $h\leq\frac52j\leq3$. Thus it is enough to show that the above quantity is negative for $0\leq u\leq9$ and $0.3\leq\beta\leq6$. This is done by the program \texttt{certificate.py}, which cuts this domain into $522$ rectangles, multiplies $Z$ and $a$ by an exponential which makes them almost constant, and which does not change the sign, and then uses the Taylor expansions around the center, together with bounds for all the errors, explained below. It finds that the inequality holds everywhere, including at $u=0$.
\end{proof}

Let us explain the bounds. We add $\frac52$ to the energies, which changes nothing. Then for complex numbers $\beta,h$ the norm of $\beta H_h$ is at most $|\beta|(15+\frac52|h|)$. So around a point $(\beta_0,u_0)$, for $|\beta-\beta_0|\leq1$ and $|u-u_0|\leq4$, we have
\[
 |Z|,|a|\leq495\,e^C ,\qquad C=(\beta_0+1)\left(15+\frac52\sqrt{u_0+4}\right)
\]
with the bound for $a$ coming from the maximum principle. By the Cauchy formula this controls the terms of big order in the expansions, and also their derivatives, on a rectangle with $|\beta-\beta_0|\leq\frac1{10}$ and $|u-u_0|\leq\frac14$. The sums over $k$ are stopped at $k=620$, where the rest is smaller than $990\,C^{621}/621!$. Finally, the rounding errors are controlled by the ball arithmetic of Johansson~\cite{Jo}, with $900$ bits.

It remains to see what happens below $72$ K. Here we only need the case $r=0$, where the problem is to show that the orbit wins.

\begin{prop}\label{lowt}
In the mean field theory, with $r=0$ and without crystal field, the orbit wins for any field $0<h\leq3\lambda$ in the magnet, and for any temperature $T\leq\frac\lambda6$.
\end{prop}

\begin{proof}
We take $\lambda=1$. Assume first $h\geq0.06$. We compare the moment of the ground state, which is negative, with the sum of the positive moments $M_k$ of the excited states, multiplied by $e^{-\beta(E_k-E_0)}$. This sum decreases with $\beta$, and \texttt{lowend.py} checks, with ball arithmetic, that it is small enough at $\beta=6$. For this purpose the interval $[0.06,3]$ is cut into $1176$ pieces.

Assume now $h\leq0.06$. We group the states with $J_z=\pm m$. In the level $\frac52$, perturbation theory gives the energies $\frac57hm-h^2f_m(h)$ for $J_z=m$, with
\[
 0\leq f_m\leq\frac{q_m}{D} ,\qquad |f_m'|\leq\frac{5q_m}{D^2} ,\qquad q_m=\frac{15}{98}\left(\frac{49}4-m^2\right) ,\qquad D=\frac{16}5 .
\]
If we write the energies of the pair as $e\pm d$, and the moments as $t\pm k$, its contribution is
\[
 2e^{-\beta e}\cosh(\beta d)\left(t-k\tanh(\beta d)\right)
\]
and the last factor decreases with $\beta$. At $\beta=6$ the above estimates, and $\tanh z\geq z-\frac{z^3}3$, show that this factor, divided by $h$, is at most $-5.64$ for $m=\frac52$, and at most $-1.22$ and $1.06$ for $m=\frac32,\frac12$. The first factor for $m=\frac12$ is at most $1.02$ times the one for $m=\frac52$, and this remains true when $\beta$ increases, because $d$ is bigger for $m=\frac52$. Finally, the other $60$ states contribute at most $10^{-4}$, by estimating the derivative with respect to $h$. So the sum is negative.
\end{proof}

We can now put everything together. This finishes the proof of Theorem~\ref{C}.

\begin{thm}\label{unique}
In the mean field theory, with $r=0$ and without crystal field, and for $T_c\leq1390$ K, there is a compensation temperature precisely when $T_c>T_*$, and in this case it is unique.
\end{thm}

\begin{proof}
For $T_c>T_*$ we have a zero by Theorem~\ref{exist}. By Proposition~\ref{lowt} it is above $\frac\lambda6$, and by Theorem~\ref{mono} it is unique. Assume now $T_c\leq T_*$. By Theorem~\ref{cross} the limit of $M/h$ at $T_c$ is negative or $0$. On the curve of the magnet we have $M/h=X+1/j$, which is strictly increasing with $T$ for $T\geq\frac\lambda6$. So we have $M<0$ there, and for $T\leq\frac\lambda6$ we can use again Proposition~\ref{lowt}.
\end{proof}

We believe that the function $R$ is decreasing for all the temperatures, and for all the values of $j$. This is what we see with a computer, without errors being controlled. At very low temperature the decrease is exponentially small.

The program \texttt{pictures.py} finds the position of the zero. It is at $317$ K for $T_c=336$ K, and it is still at $314$ K for $T_c=687$ K. So the compensation temperature almost does not depend on the Curie temperature. The reason is that the value of $j$ which is needed for having a zero at the temperature $T$ increases very quickly, when $T$ goes down from $T_*$. In fact, to obtain the zero at $305$ K we would need a Curie temperature of about $1360$ K.

\section{Exact zeros without mean field}

At zero temperature we do not need the mean field theory. We consider the Hamiltonian
\[
 H=\lambda\sum_iL_i\cdot S_i-\sum_{i\neq j}K_{ij}S_i\cdot S_j ,
\]
with $\lambda>0$, and with $K_{ij}\geq0$ connecting all the ions. We allow some of the ions to be Gd$^{3+}$, where $L_i=0$ and $S_i=\frac72$, placed anywhere in the lattice.

The idea is to forget that $L_i$ and $S_i$ belong to the same atom. We can regard $H$ as a Heisenberg model for the vectors $L_i$ and $S_i$, with the $S_i$ on one side and the $L_i$ on the other. The forces inside each side are ferromagnetic or $0$, and the forces between the sides are antiferromagnetic. This is exactly the situation in the theorem of Lieb and Mattis~\cite{LM}.
\begin{center}
\begin{tikzpicture}[x=2cm,y=1.5cm,font=\small]
\foreach\x in{0,1,2,4}{\draw[brown,thick](\x,0)--(\x,1);\fill[magenta](\x,0)circle(3pt);}
\draw[blue,thick](0,1)--(4,1);\draw[blue,thick](0,1)to[bend left=25](2,1);\draw[blue,thick](1,1)to[bend left=25](3,1);\draw[blue,thick](2,1)to[bend left=25](4,1);
\foreach\x in{0,1,2,3,4}\fill[blue](\x,1)circle(3pt);
\node[left]at(-.3,1){spins $S_i$};\node[left]at(-.3,0){orbits $L_i$};\node[below]at(3,.9){Gd};
\node[right]at(4.3,1){$K_{ij}$, ferromagnetic};\node[right]at(4.3,.5){$\lambda$, antiferromagnetic};
\end{tikzpicture}
\end{center}

\begin{thm}\label{ground}
With $n$ ions {\rm Sm}$^{3+}$ and $m$ ions {\rm Gd}$^{3+}$, the ground states have total angular momentum $J=\frac12|5n-7m|$, and their space has dimension $2J+1$. For $7m<5n$ the magnetization of the ground state with $J_z=J$, with the orbit counted positively, satisfies
\[
 M\geq-7m+\frac{5n+7m}{5n-7m+2} .
\]
In particular for pure samarium we have $M\geq\frac{5n}{5n+2}$, and so the orbit wins.
\end{thm}

\begin{proof}
The maximal angular momenta of the 2 sides are $b=\frac{5n}2+\frac{7m}2$ for the spins, and $5n$ for the orbits, so the first assertion follows from~\cite{LM}. Assume now $7m<5n$, and consider the ground state with $J_z=J=5n-b$. We decompose it according to the total angular momenta $l$ of the orbits, and $s$ of the spins. The total spin $S_z$ preserves these numbers, and for each component we have
\[
 \langle S_z\rangle=\frac{J(J+1)+s(s+1)-l(l+1)}{2(J+1)}\geq-\frac{Js}{J+1}\geq-\frac{Jb}{J+1} ,
\]
because $l\leq J+s$ and $s\leq b$. So $M=J+\langle S_z\rangle\geq J-b+\frac b{J+1}$, which is the number in the statement.
\end{proof}

For a single ion we get $M\geq\frac57$, which is an equality. In general the lower bound is reached when the exchange goes to infinity, because then all the spins are parallel. We checked this with the program \texttt{pair.py}, which computes exactly the ground state of the pairs Sm-Sm and Sm-Gd, for several values of the exchange.

In the above theorem the winner for $m\geq1$ depends on the forces. By changing their strength we obtain magnets with exactly no magnetization, for any lattice.

\begin{thm}\label{clusters}
Consider a lattice as above, with fixed exchange forces $K_{ij}$, and multiply all of them by a number $g>0$. Assume that we have
\[
 1\leq m<\frac{5n+2}{49} .
\]
Then there is a value of $g$ for which the magnetization vanishes on all the ground states, although their angular momentum is $J=\frac12(5n-7m)\neq0$.
\end{thm}

\begin{proof}
By Theorem~\ref{ground} the ground state with $J_z=J$ is unique, for any $g>0$, and so its magnetization $M$ depends continuously on $g$. Let $A=\frac{5n}2$ and $B=\frac{7m}2$, so that $J=A-B$. When $g\to0$ all the limits of the ground state have the ions of Sm in the level $\frac52$, where $S_i=-\frac57J_i$. Let $B_z$ be the total spin of the ions of Gd. Then the total spin is $-\frac57(J-B_z)+B_z$, and so for such a state we have
\[
 M=\frac27J+\frac{12}7\langle B_z\rangle .
\]
We decompose this state according to the total angular momenta $a$ of Sm and $b'$ of Gd. Since $a\leq J+b'$ and $b'\leq B$, the computation in the proof of Theorem~\ref{ground} gives $\langle B_z\rangle\geq-\frac{JB}{J+1}$. So at the limit we have
\[
 M\geq\frac J{J+1}\left(\frac27(A+1)-2B\right)=\frac J{J+1}\left(\frac{5n+2}7-7m\right)>0 .
\]
When $g\to\infty$ all the spins are parallel, with total spin $b=A+B$, and the spin-orbit coupling becomes a positive multiple of $L\cdot S$, for the total $L$ and $S$. So $L$ is maximal, and opposite to $S$, and the inequalities in the proof of Theorem~\ref{ground} become equalities,
\[
 M\to-7m+\frac{5n+7m}{5n-7m+2} .
\]
This number is negative when $5n+7m<7m(5n-7m+2)$, which holds for all the $n,m$ in the statement. So $M$ vanishes for some $g$. By the Wigner-Eckart theorem the magnetization is then $0$ on all the ground states.
\end{proof}

The simplest example is $n=10$ and $m=1$, with $J=\frac{43}2$. When all the pairs of ions are coupled in the same way, the first inequality is an equality, and $M$ goes from $\frac{43}{105}$ to $-\frac{86}{15}$ when $g$ increases. The program \texttt{triangle.py} checks the 2 limits for $n=2$ and $m=1$, where they are $-\frac{111}{35}$ and $-\frac{18}5$.

These clusters also show that there are 2 different zeros. When adding Gd the magnetization vanishes first, at a proportion of Gd which depends on the forces. For weak forces, equal for all the pairs, and for big $n$, this is $\frac5{54}$, which means about 9 percent, and for strong forces already 1 ion of Gd is enough for the spin to win. The angular momentum vanishes much later, at $7m=5n$, which means about 42 percent, and there the magnet should behave as an antiferromagnet.

\section{Spin waves at low temperature}

We go now to low temperature, with no crystal field and with only samarium. In the mean field theory all the excitations have a gap, and the changes are exponentially small. But in the real magnets there are spin waves. What do they do to our battle? The first observation is exact, and holds for the full quantum model in section 8.

\begin{prop}\label{uniform}
Consider the ground states from Theorem~{\rm\ref{ground}}, for $n$ ions {\rm Sm}$^{3+}$, and let $S$ be the average of the total spin when $J_z=-J$. Then in the ground state with $J_z=-J+k$ the averages of $J_z$ and $S_z$ are
\[
 -J\left(1-\frac kJ\right) ,\qquad S\left(1-\frac kJ\right)
\]
and so the orbit and the spin remain proportional, for any $k$.
\end{prop}

\begin{proof}
The ground states form a representation of dimension $2J+1$, and by the Wigner-Eckart theorem the vector $\sum_iS_i$ is proportional to $\sum_iL_i+S_i$ on it.
\end{proof}

These states are the uniform spin waves, with $k$ being their number. So the uniform spin waves do not help the spin, nor the orbit. Let us look now at the other ones. We use the linear spin wave theory, with all the levels of the ion. Let $H_h=\lambda L\cdot S-hS_z$ be the Hamiltonian of an ion in the mean field $h=js$, at zero temperature, with $j=2\sum_iK_{0i}$, and let $e_n$ be its energies, counted from the ground state $v_0$, which has $J_z=-J_0$ with $J_0=\frac52$. For a wave vector $q$ we denote
\[
 \gamma=\frac{\sum_iK_{0i}\cos(q\cdot r_i)}{\sum_iK_{0i}} .
\]
In a wave of frequency $\omega$ the transverse spin of an ion oscillates, and it is produced by the transverse field of the other ions, which is $j\gamma$ times the transverse spin itself. By computing the response of the ion, we obtain that the spin waves are given by the following equation, which is standard for the lanthanides, see~\cite{JM}, with the sum being over the excited states,
\[
 \frac{j\gamma}2\sum_{n\geq1}\left(\frac{|\langle v_n,S^+v_0\rangle|^2}{e_n-\omega}+\frac{|\langle v_n,S^-v_0\rangle|^2}{e_n+\omega}\right)=1 .
\]

In this approximation we ignore the forces between the waves, and the small change of $s$ which is due to the quantum fluctuations. Each wave changes $J_z$ by $1$, and we denote by $\sigma$ the amount of spin that it takes from the ground state. By definition $\sigma$ is the derivative of $\omega$ with respect to a field acting only on the spins.

\begin{thm}\label{wave2}
In the linear spin wave theory, for the long waves, where $\gamma\to1$, we have
\[
 \omega\simeq(1-\gamma)\frac{js^2}{J_0} ,\qquad\sigma=\frac s{J_0}-\kappa\,\omega+\ldots ,\qquad\kappa=\frac{2s}{J_0}\left(\frac p{J_0}-\frac{J_0}{h(s-hs')}\right) ,
\]
where $s'$ is the derivative of $s$ with respect to $h$, and $p=\frac12\sum_{n\geq1}(|\langle v_n,J^+v_0\rangle|^2+|\langle v_n,J^-v_0\rangle|^2)/e_n$. When $j/\lambda$ is small we have $\kappa\simeq\frac{24}{49\lambda}$.
\end{thm}

\begin{proof}
Since $L\cdot S$ commutes with $J^\pm$ we have $[H_h,J^\pm]=\mp hS^\pm$, and so $\langle v_n,S^\pm v_0\rangle=\mp\frac{e_n}h\langle v_n,J^\pm v_0\rangle$. By using this, the sum in the above equation is
\[
 \frac2{h^2}\left(hs+J_0\omega+p\,\omega^2+\ldots\right) .
\]
Indeed, the term of order $0$ comes from $\langle[S^-,J^+]\rangle=-2\langle S_z\rangle$, and the term of order $1$ comes from $\langle[J^-,J^+]\rangle=-2\langle J_z\rangle=2J_0$. So the equation is $j\gamma(hs+J_0\omega+p\omega^2+\ldots)=h^2$, and with $h=js$ this gives the formula of $\omega$. We add now a field $b$ on the spins. The equation remains the same, with $h=js+b$, and so the derivative of $h$ with respect to $b$ at $b=0$ is $s/(s-hs')$. By taking the derivative of the equation, with $\gamma$ being fixed, we obtain
\[
 \sigma=\frac s{s-hs'}\cdot\frac{s-hs'+2J_0\omega/h}{J_0+2p\,\omega}
\]
up to terms of order $\omega^2$, which is the second formula. Finally, for $j\to0$ we have $s=\frac{25}{14}$, and by perturbation theory, with $D=\frac72\lambda$, the first excited state is at $\frac57h(1-\frac{6h}{7D})$. So $p=\frac7{2h}(1+\frac{6h}{7D})$, and $s-hs'=\frac{25}{14}$ up to terms of order $h^2$, which gives $\kappa=\frac{12}{7D}=\frac{24}{49\lambda}$.
\end{proof}

The program \texttt{magnons.py} computes $\kappa$ for any $j$, and it checks the above formulas with the solutions of the equation. We have $\kappa\lambda=0.49,0.72,0.93,1.13$ for $j=1,75,160,300$ K. In fact the sign of $\kappa$ can be determined for any $j$, by algebra.

\begin{thm}\label{kappa}
The number $\kappa\lambda$ is positive, and strictly increasing with $j/\lambda$, with its values filling the interval $(\frac{24}{49},\frac85)$.
\end{thm}

\begin{proof}
We take $\lambda=1$, and we use $e=-2E_0-25-5h$, where $E_0$ is the ground energy of $H_h$. Let $A_r$ be the matrix of $2H_h+25+5h+e$ on the vectors with $J_z=-\frac52+r$, for $r=-1,0,1$. Its entries are polynomials in $h,e$, and the ground state is given by $P=0$, with $P=det(A_0)$. By computing the projection on the ground state, and the inverses of $A_{\pm1}$, with determinants, all the numbers in Theorem~\ref{wave2} become rational functions of $h,e$, for instance $s=\frac52-P_h/(2P_e)$. So we have $\kappa=\frac2{25}\cdot\frac UV$, with $U,V$ polynomials. The derivative with respect to $h$ along the curve $P=0$ has the same sign as the following polynomial, because $P_e>0$ on this curve,
\[
 K=V(P_eU_h-P_hU_e)-U(P_eV_h-P_hV_e) .
\]
Now we have $0<e<5$ for $h>0$, and the change of variables
\[
 e=\frac5{1+x} ,\qquad h=\frac{x(7+10x)}{2(1+x)}-\frac{x^2}{2(1+x)^3(1+y)}
\]
with $x,y>0$ covers the curve $P=0$. Indeed, for $e$ fixed the lowest eigenvalue of $A_0$ increases with $h$, and $P$ has different signs for $y\to0$ and for $y\to\infty$. The program \texttt{kappa.py} computes $U,V,K$, and $s-hs'$ too, in the variables $x,y$, with integers only. After multiplying by powers of $1+x$ and $1+y$, it finds that all the coefficients are positive, and for $K$ there are $23253$ of them. So $\kappa$ is positive, and strictly increasing with $h$, and so with $j=h/s$.

The limit for $j\to0$ was computed in Theorem~\ref{wave2}. For $j\to\infty$ the ground state becomes the state with $S_z=\frac52$ and $L_z=-5$. We have $s=\frac52$ up to terms of order $h^{-2}$, and in the formula of $p$ only $L^+$ contributes at the limit, with a matrix element whose square is $10$, and with a gap of $\frac52$. So $p\to2$, and $\kappa\to2\cdot\frac45=\frac85$.
\end{proof}

Here is the number $\kappa\lambda$ as a function of $j$, for $\lambda=430$ K, with the dashed lines being the 2 limits.
\begin{center}
\begin{tikzpicture}[x=.0068cm,y=2.3cm,font=\small]
\draw[->](0,0)--(1600,0)node[right]{$j$ (K)};\draw[->](0,0)--(0,1.85)node[above]{$\kappa\lambda$};
\foreach\x in{400,800,1200}\draw(\x,.03)--(\x,-.03)node[below]{$\x$};\foreach\y in{.5,1,1.5}\draw(12,\y)--(-12,\y)node[left]{$\y$};
\draw[dashed,brown](0,.4898)--(1550,.4898)node[right]{$24/49$};\draw[dashed,brown](0,1.6)--(1550,1.6)node[right]{$8/5$};
\draw[magenta,thick]plot[smooth]coordinates{(1,.4931) (50,.6507) (100,.7912) (160,.9263) (200,.9978) (300,1.1279) (400,1.2125) (500,1.2707) (650,1.3301) (800,1.3703) (1000,1.4075) (1250,1.4391) (1500,1.4614)};
\end{tikzpicture}
\end{center}

So a spin wave always takes from the magnet less spin than its part, and this helps the spin. Here is what this means for the temperature.

\begin{thm}\label{low}
Consider a simple cubic lattice, with exchange between the nearest neighbors. In the linear spin wave theory, at low temperature, and with $r_0=\frac12(\frac{J_0}s-1)$, the angular momentum and the spin decrease in the same proportion, at the order $T^{3/2}$, and we have
\[
 R(T)=r_0-\frac{3\,\zeta(5/2)J_0\kappa}{4s^2}\cdot\frac{T^{5/2}}{(4\pi D_0)^{3/2}}+\ldots ,\qquad D_0=\frac{js^2}{6J_0} ,
\]
with the distance between the neighbors being $1$. So for a magnet with $r$ slightly below $r_0$, the spin wins above a compensation temperature which is proportional to $(r_0-r)^{2/5}$.
\end{thm}

\begin{proof}
For this lattice $1-\gamma\simeq\frac{q^2}6$, and so $\omega\simeq D_0q^2$. By integrating over $q$ the number of waves for each ion is $n=\zeta(\frac32)(\frac T{4\pi D_0})^{3/2}$, and their energy is $\varepsilon=\frac32\zeta(\frac52)T(\frac T{4\pi D_0})^{3/2}$, at the leading order. The angular momentum becomes $J_0-n$, and by Theorem~\ref{wave2} the spin becomes $s-\frac s{J_0}n+\kappa\varepsilon$. So the corrections of order $T^{3/2}$, and all those which are proportional to $(J_0,s)$, disappear from the quotient, and we have
\[
 R=\frac12\left(\frac{J_0-n}{s(1-n/J_0)+\kappa\varepsilon}-1\right)\simeq r_0-\frac{J_0\kappa\varepsilon}{2s^2} ,
\]
which is the formula in the statement. The last assertion follows from $\kappa>0$.
\end{proof}

Here is the function $R(T)$ for $j=160$ K, where $T_c=336$ K, in the mean field theory, in blue, and as computed with the spin waves alone, over all the vectors $q$, in magenta.
\begin{center}
\begin{tikzpicture}[x=.1cm,y=260cm,font=\small]
\draw[->](0,.095)--(0,.1105)node[above]{$R$};\draw[->](0,.095)--(88,.095)node[right]{$T$ (K)};
\foreach\x in{20,40,60,80}\draw(\x,.0952)--(\x,.0948)node[below]{$\x$};
\foreach\y in{.1,.105}\draw(.6,\y)--(-.6,\y)node[left]{$\y$};
\draw[blue,thick]plot[smooth]coordinates{(0,0.10726) (13,0.10726) (27,0.10719) (40,0.10654) (54,0.10481) (67,0.10205) (81,0.09846)};\draw[magenta,thick]plot[smooth]coordinates{(0,0.10726) (5,0.10725) (10,0.10722) (15,0.10716) (20,0.10703) (30,0.10650) (40,0.10545) (50,0.10381) (60,0.10158) (70,0.09882)};
\node[blue]at(79,.1025){mean field};\node[magenta]at(50,.1){spin waves};
\end{tikzpicture}
\end{center}

So the spin waves start earlier, as expected, and they push in the same direction as the mean field theory. This suggests that the function $R$ is decreasing in the full model too, and that our picture of the battle, with the orbit winning at low temperature, and the spin coming back when the temperature increases, is the correct one.

\section{Dreams of room temperature}

We have now a recipe for a magnet without magnetization, having samarium as only magnetic atom, and with no doping. Let us put everything together. Here is the temperature of the zero, as a function of the Curie temperature, without crystal field, and for $r=0,0.05,0.1,0.15$, from top to bottom.
\begin{center}
\begin{tikzpicture}[x=.0165cm,y=.0125cm,font=\small]
\draw[->](0,0)--(740,0)node[right]{$T_c$ (K)};\draw[->](0,0)--(0,370)node[above]{zero (K)};
\foreach\x in{200,400,600}\draw(\x,5)--(\x,-5)node[below]{$\x$};
\foreach\y in{100,200,300}\draw(6,\y)--(-6,\y)node[left]{$\y$};
\draw[dashed,brown](0,295)--(700,295)node[right]{room};\draw[dotted](0,0)--(365,365);
\draw[magenta,thick]plot coordinates{(317.6,317.6) (319,317.5) (336,317.4) (369,317.1) (421,316.6) (479,316.1) (568,315.2) (687,313.9)};\draw[blue,thick]plot coordinates{(214.2,214.2) (251,210.8) (282,208.1) (303,206.2) (319,204.7) (336,203.3) (369,200.2) (421,195.6) (479,190.2) (568,181.6) (687,169.0)};\draw[blue,thick]plot coordinates{(130.6,130.6) (140,128.3) (175,120.2) (211,111.1) (251,101.1) (282,92.55) (303,86.21) (319,80.81) (336,74.79) (369,59.55) (397,0)};\draw[blue,thick]plot coordinates{(60.3,60.3) (71,54.87) (93,42.83) (116,21.88) (120,0)};
\node[above]at(600,315){$r=0$};\node[above]at(600,182){$0.05$};\node at(355,100){$0.1$};\node at(135,45){$0.15$};
\end{tikzpicture}
\end{center}

So each curve starts on the diagonal, at $T_*(r)$, and then it decreases. For $r=0.1$ and $r=0.15$ it reaches the zero temperature, at $T_c=400$ and $120$ K, and after this the spin wins everywhere. A small metallic part makes the life easier for the Curie temperature, but it moves the zero to lower temperatures. For having the zero near the room temperature we need $r$ to be smaller than about $0.01$, and $T_c$ to be above $300$ K.

What about the crystal field? We have seen that it can close the windows, when the corrections to the locking are small. For $T_c$ around $300$ K we are far from this regime. We use the complete ion, with $r=0$. We took crystal fields of the size of those in SmZn and SmAl$_2$, or bigger, and 2 values of the exchange, $j=160$ and $j=200$ K. At each temperature we choose the direction of the spins which minimizes the free energy, with the program \texttt{equilibrium.py}. We compare the 3 axes, and at the zeros we also compare with the other directions, starting from random ones. In all the cases we find exactly one zero, and here is its temperature, in K.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|c|c|c|c|c|c|c|c|}\hline
$A_4$ (K)&0&200&$-200$&400&200&200&$-200$&$-200$\\\hline
$A_6$ (K)&0&0&0&0&139&$-100$&139&$-100$\\\hline
direction&any&111&001&111&111&111&001&001\\\hline
zero for $j=160$, $T_c=336$--352 K&317&301&306&245&209&242&159&174\\\hline
zero for $j=200$, $T_c=450$--464 K&316&310&320&263&213&244&150&178\\\hline
\end{tabular}
\end{center}

In one of these cases, $j=200$, $A_4=200$, $A_6=-100$, the spins are along $110$ at zero temperature, and they turn to $111$ before the zero. So the crystal field does not destroy the zero, it only moves it, and usually to lower temperatures. In the following picture we have the zero as a function of $A_4$, for the first value of the exchange, with $A_6=0$ in magenta, and with $A_6=139$ K, which is the biggest value found in~\cite{AIM}, in blue.
\begin{center}
\begin{tikzpicture}[x=.0105cm,y=.0115cm,font=\small]
\draw[->](-430,0)--(560,0)node[right]{$A_4$ (K)};\draw[->](-430,0)--(-430,380)node[above]{zero (K)};
\foreach\x in{-400,-200,0,200,400}\draw(\x,5)--(\x,-5)node[below]{$\x$};
\foreach\y in{100,200,300}\draw(-422,\y)--(-438,\y)node[left]{$\y$};
\draw[dashed,brown](-420,295)--(540,295)node[right]{room};
\draw[magenta,thick]plot coordinates{(-400,278.9) (-320,290.6) (-240,301.3) (-160,310.1) (-80,315.9) (0,317.4) (80,315.3) (160,307.5) (240,293.9) (320,273.7) (400,244.7) (480,199.0)};\draw[blue,thick]plot coordinates{(-400,158.0) (-320,157.6) (-240,158.1) (-160,159.6) (-80,162.0) (0,165.3) (80,169.1) (90.3,169.6)};\draw[blue,thick]plot coordinates{(88.3,181.6) (91,182.4) (100,185.0) (160,200.4) (240,216.4) (320,227.0) (400,232.5) (480,233.1)};
\end{tikzpicture}
\end{center}

With $A_6=0$ the zero disappears only for $A_4=543$ K, where the spin starts to win at zero temperature, and this is a splitting of 490 K, and for negative $A_4$ we found no limit, down to $-600$ K, with \texttt{dream.py}. In SmZn, SmCd and SmAl$_2$ the values of $A_4$ are between $50$ and $250$ K.

The crystal field also lowers the crossover temperature, in all the cases that we tried, and so the Curie temperature which is needed. The program \texttt{dream\_zeros.py} gives $318$ K without field, $298$ K for $A_4=200$ K and $A_6=0$, and $207$ K for $A_4=200$ K and $A_6=139$ K. For big fields the situation is more complicated. For $A_4=400$ K and $A_6=0$ there are 2 crossovers, at $90$ and $210$ K, and the orbit wins near $T_c$ only between them, and for $A_4=-200$ K and $A_6=-100$ K there is no crossover, and the spin always wins near $T_c$.

Let us look now at the blue curve. It has 2 branches, computed with \texttt{equilibrium.py}, one with the spins along $001$, for $A_4$ below $90.3$ K, and the other one along $111$, for $A_4$ above $88.3$ K. Between these 2 values something interesting happens. For $A_4=90$ K the magnetization vanishes at $169.6$ K, with the spins along $001$, and the spin starts to win. Then at $171.3$ K the spins turn to $111$, where the orbit still wins, and the magnetization vanishes again at $182.1$ K. So with a crystal field we can have a magnet with 2 compensation temperatures. Here is its magnetization, in units of $10^{-3}$ Bohr magnetons, with the dashed lines being the states which are not at equilibrium.
\begin{center}
\begin{tikzpicture}[x=.17cm,y=.085cm,font=\small]
\draw[->](152,0)--(206,0)node[right]{$T$ (K)};\draw[->](153,-26)--(153,34)node[above]{$M$};
\foreach\x in{160,170,180,190,200}{\draw(\x,.7)--(\x,-.7);\node[below]at(\x,-26){$\x$};}
\foreach\y in{-20,20}\draw(153.4,\y)--(152.6,\y)node[left]{$\y$};
\draw[magenta,thick](155,17)--(160,11.15)--(165,5.32)--(171.3,-1.95);\draw[magenta,thick,dashed](171.3,-1.95)--(180,-11.81)--(190,-22.8);
\draw[blue,thick](171.3,14.94)--(175,9.72)--(180,2.83)--(190,-10.36)--(200,-22.72);\draw[blue,thick,dashed](160,31.54)--(165,24.08)--(171.3,14.94);
\draw[brown,thick,dotted](171.3,-1.95)--(171.3,14.94);\fill[magenta](169.6,0)circle(2pt);\fill[blue](182.1,0)circle(2pt);
\node[magenta]at(157.5,7){$001$};\node[blue]at(196,-11){$111$};\node[left]at(149,12){orbit wins};\node[left]at(149,-12){spin wins};
\end{tikzpicture}
\end{center}

To summarize, what we need is a cubic compound with the following properties.
\begin{itemize}\setlength{\itemsep}{0pt}
\item The ions Sm$^{3+}$ are the only magnetic atoms, and they are ordered ferromagnetically.
\item There are few conduction electrons, or none, so that $r$ is close to $0$.
\item The Curie temperature is above 200--300 K, depending on the crystal field.
\item The field $A_6$ is small, if we want the zero to be near the room temperature.
\end{itemize}

The difficulty is that the exchange between the ions of samarium is usually mediated by the conduction electrons, and so the second and the third property are in conflict. SmN is a semiconductor, with a magnetization of only $0.035$ Bohr magnetons~\cite{Me}, but it orders at 27 K. It becomes superconducting when doped~\cite{AR}, and according to~\cite{MRT} its small magnetization is due to the crystal field. SmScGe and SmScSi order at 270 K~\cite{Si}, which is among the highest temperatures for compounds where only samarium is magnetic, but they are metals, and in SmScGe the spin wins~\cite{KDM}. They are not cubic either. For more on these magnets we refer to~\cite{KG}. For Sm$_2$Al a compensation point was reported at about 60 K, without doping~\cite{KSN}. There is also recent progress on the semiconductors made of SmN and GdN, where a complete compensation was found by Miller et al.~\cite{Mi}, at low temperature, with Gd. On the other hand, in SmCo$_5$ the order of samarium survives up to 1000 K, because of cobalt. Here Givord et al.~\cite{GLS} calculated, from measurements at lower temperatures, that the winner inside the ion should change at about 350 K, which is close to our $T_*$. But the more recent measurements of Kohlmann, Hansen and Nassif~\cite{Ko} found no change of sign, at any temperature. This is not a contradiction with our results, because the crystal field is big in SmCo$_5$, and the exchange field comes from cobalt, but it shows that the experiments have the last word.

So in theory the temperatures are the good ones, and what is missing is the right compound. We end with some questions.

\begin{question}
Is there a compound with the above $4$ properties?
\end{question}

Since the exchange through the conduction electrons gives a number $r$ which is not small, one could look for another mechanism. In SmCo$_5$ the exchange field comes from another magnetic atom, but then the magnetization of this atom must be compensated too.

\begin{question}
Can one prove without a computer that the function $R$ is strictly decreasing, in the mean field theory, for all the temperatures, and is this still true with a crystal field?
\end{question}

Without crystal field we have proved this above $72$ K, with a computer, and at the first order in $T_c/T_0$, by hand. With a crystal field this is not true in general, as we saw with the above example having 2 zeros, and the question is about the good conditions on the field.

\begin{question}
Is the function $R$ decreasing in the full quantum model, for a $3$-dimensional lattice?
\end{question}

The locking theorem, the theorem about the torque and the results in section 8 hold for the full model, and the spin waves say that the answer should be yes at low temperature. A proof, or a serious computation near the compensation temperature, would be very interesting. The following result summarizes the situation for the ideal magnet.

\begin{thm}\label{dream}
In the mean field theory, a ferromagnet made of ions {\rm Sm}$^{3+}$, with no crystal field, no metallic part, and $T_c>T_*$, has zero magnetization at a certain temperature $0<T<T_c$, which is unique when $T_c\leq1390$ K. At this temperature the spins are ordered, the angular momentum is not $0$, and when a uniform magnetic field is turned on, it exerts no torque on the magnet at the initial time.
\end{thm}

\begin{proof}
This follows from Theorem~\ref{exist}, from Theorem~\ref{unique} and from Theorem~\ref{torque}, the argument for the torque being the same in the mean field theory, where the field acting on each spin is parallel to the average spin, and so the exchange exerts no total torque.
\end{proof}

Such a magnet would be a strange object. It would be as ordered as an iron magnet, and at a certain temperature its total magnetic moment would be $0$, and it would come back when we make the magnet slightly warmer or colder.

\end{document}